\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.12in,vmargin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{enumitem,booktabs,xcolor}
\definecolor{ink}{HTML}{173E60}
\definecolor{citeink}{HTML}{14514C}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=citeink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Hitting probabilities and dimensions of contacts for Gaussian fields and stochastic heat systems},pdfauthor={Xuyang Peng}}
\setlist{leftmargin=*,topsep=.4em,itemsep=.35em,parsep=0pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{theorema}{Theorem A}
\newtheorem*{theoremb}{Theorem B}
\newtheorem*{theoremc}{Theorem C}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\title{\bfseries Hitting probabilities and dimensions of contacts\\
for Gaussian fields and stochastic heat systems}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove that the probability of hitting a bounded Borel set by an $N$-parameter fractional Brownian field of index $H$ in $\mathbb R^d$, on a box with nonempty interior away from zero, is comparable to its capacity of exponent $d-N/H$. This answers Xiao's question on polar sets. At equality the kernel is logarithmic.

For Gaussian fields with directional prediction bounds, we bound the energy of the mean of any random subprobability carried by the graph by a constant times its expected mass. This yields two-sided estimates for general space-time targets and resolves Conjecture~1.7 of Hakiki, Lee and Xiao on point polarity for regularly varying scales. We show that certain unregularized thermal energy infima vanish on every product of uncountable compact sets. We characterize strict Hausdorff and packing dimension tails of contacts and obtain optimal constants for a single Martin capacity in the Brownian case.

For coupled uniformly elliptic stochastic heat systems with bounded Lipschitz coefficients we prove the supercritical capacity upper bound of exponent $d-6$. Conditional density estimates and simultaneous control of predictions on sparse lists of scales give two-sided hitting estimates and inverse-image dimension formulas.
\end{abstract}

\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}

Let $B^H$ be the centered Gaussian field on $\mathbb R^N$ with $d$ independent coordinates and scalar covariance
\[
 \mathbb E B^H_1(t)B^H_1(s)
     =\tfrac12\big(|t|^{2H}+|s|^{2H}-|t-s|^{2H}\big),
                   \qquad 0<H<1 .
\]
Which deterministic sets does this field miss almost surely? For $N<Hd$, Xiao asked whether vanishing Bessel--Riesz capacity is the exact criterion \cite[after Corollary 3.1]{X99}. The familiar lower estimate by capacity and upper estimate by Hausdorff measure leave a gap even for one parameter \cite{X99,Xsurvey,BLX,NV}. At the critical dimension the natural capacity is logarithmic and the corresponding Hausdorff upper estimate gives only a counting bound. We start with a consequence of our graph theorem.

Throughout, $\mathcal P(F)$ denotes probabilities carried by $F$. For the singularity exponent $\alpha$ write
\[
 k_\alpha(r)=
 \begin{cases}
  1+r^{-\alpha},&\alpha>0,\\
  1+\log^+(1/r),&\alpha=0,\\
  1,&\alpha<0,
 \end{cases}
 \qquad
 \begin{aligned}
 I_\alpha(\nu)&=\iint k_\alpha(|x-y|)\,\nu(dx)\nu(dy),\\
 \operatorname{Cap}_\alpha(F)&=\big[\inf_{\nu\in\mathcal P(F)} I_\alpha(\nu)\big]^{-1}.
 \end{aligned}
\]
Use the right limit at zero, $\inf\varnothing=\infty$ and $1/\infty=0$. A box is a bounded closed product of intervals. For a positive kernel $K$ we similarly use $\operatorname{Cap}_K$ with energy $I_K$ defined by integration against the two copies of the measure. For a finite positive measure $\mu$, we write $\|\mu\|$ for its total mass and $\mu|_A$ for its restriction to $A$. In comparisons $\asymp$, both constants are positive and finite.

\begin{theorema}[Fractional Brownian fields]
Let $D\subset\mathbb R^N$ be a box with nonempty interior and $0\notin D$. For every Borel $F\subset [-M,M]^d$,
\[
 \mathbb P\{B^H(D)\cap F\ne\varnothing\}
                      \asymp \operatorname{Cap}_{d-N/H}(F).
\]
For the fractional Brownian sheet of indices $H_i\in(0,1)$ on a box $D\subset(0,\infty)^N$ with nonempty interior, the exponent is $d-\sum_i 1/H_i$. Constants may depend on the box, the indices, $M$ and $d$.
\end{theorema}

Thus positivity for arbitrary Borel targets follows by exhaustion. The result for the Brownian sheet itself is classical \cite{KS}. Dalang, Mueller and Xiao \cite{DMXG} established critical polarity of singletons for a large class of Gaussian fields. Theorem~A treats the full polar ideal, including sets of the borderline dimension. It follows in Section~\ref{sec:applications} from Theorem~\ref{thm:graph}.

\subsection{A prediction problem}

For a continuous field $X$ write $\Gamma=\{(t,X(t)):t\in D\}$. For a parameter--value set $G$, the probability in question is $\mathbb P\{\Gamma\cap G\ne\varnothing\}$. In the fractional Brownian example the relevant energy of a probability $\mu$ on $G$ is
\[
 \sup_{\epsilon>0}\iint p_{\epsilon^2+|t-s|^{2H}}(x-y)
                   \,\mu(dt\,dx)\mu(ds\,dy),
\]
where $p_v$ is the centered normal density of covariance $vI_d$. A positive smoothing width accounts for possible atoms of the time marginal. It also matters for diffuse time marginals. In Section~\ref{sec:diagonal} we show that taking the pointwise kernel limit before integration gives a degenerate variational problem on products of uncountable compact sets. This affects particular integral formulas in the literature \cite{KX,LX,EHdim,TS}. We distinguish those formulas from the classical thermal capacity defined through bounded potentials \cite{Watson}.

The lower hitting estimate follows from a second moment. The problem is the converse. A hit chooses a parameter on the basis of the entire path. Conditioning on the field up to a deterministic hyperplane gives a nondegenerate Gaussian prediction beyond it, but the mean can differ from the observed value by many standard deviations. A frequency bound on bad scales would still allow all the energy to sit on a sparse list of such scales.

The main estimate is the following bound for every random subprobability $\nu$ carried by $\Gamma$,
\[
          E(\mathbb E\nu)\le C\,\mathbb E\|\nu\|.
\]
Here $E$ is the regularized energy defined in (4). A point mass selected on the event of a hit gives the upper hitting estimate. Applying the same inequality to restrictions of random measures on the contact set will give the dimension estimates. At a fixed smoothing width let $K$ be the best constant. On the event that a particular normalized prediction exceeds $L$, a change of Gaussian mean gains an exponential factor in $L^2$. Translating the graph back costs only a polynomial in $L$ by a Fourier comparison. This gives a small multiple of $K$ on the exceptional part of one parameter cell. We square the sum of the bad energy contributions. In each pair of scales we take the gain at the coarser one and apply $K$ to all finer interactions together. The resulting inequality bounds $K$ uniformly in the smoothing. The only maximal inequalities needed here are for one-parameter filtrations.

Strong local nondeterminism or its sectorial variant supplies our prediction hypothesis on interior boxes. Indeed the separation from every observed point, or from every observed coordinate in the separating direction, is at least the gap from the cut. One passes from finite sets to the closed Gaussian span. We give the precise one-sided condition in Section~\ref{sec:graph}. It handles arbitrary Borel time sets, moving targets and independent Gaussian perturbations. The marginal and metric upper bounds alone are familiar from Hausdorff hitting estimates \cite{Sohl}. For regularly varying canonical scales the same argument proves Conjecture~1.7 of Hakiki, Lee and Xiao \cite{HLX} under their stated hypotheses. Their Theorem~1.6 gives the necessary condition and settles the logarithmic-power case. The general test for a point to be polar is divergence of $\int_{0^+}r^{N-1}\sigma(r)^{-d}\,dr$.

\subsection{The size of the contact set}

For a Borel map $g:G\to\mathbb R^k$ we study $S=g(G\cap\Gamma)$. For $G=E\times F$, the two coordinate maps give $X(E)\cap F$ and $E\cap X^{-1}(F)$. Both dimensions may be random even conditional on a hit. We set the dimension of the empty set and the supremum of an empty set of exponents to zero.

\begin{theoremb}[Dimension tails, spatial form]
Let $D,B^H$ be as in Theorem~A and $G\subset D\times[-M,M]^d$ be Borel. Fix $0\le\gamma<d$. Consider probabilities $\mu$ on $G$ satisfying, for some $q>\gamma$ and some finite $C_\mu$,
\[
        \mu(B\times Q)\le C_\mu r^d v^q
       \quad(0<v\le r\le1)
\]
for all parameter cubes $B$ of side $r^{1/H}$ and value cubes $Q$ of side $v$. Then
\[
 \mathbb P\{\dim_H\{B^H(t):(t,B^H(t))\in G\}>\gamma\}
 \asymp
 \left[\inf_\mu \iint_{t\ne s} p_{|t-s|^{2H}}(x-y)
                           \,\mu(dt\,dx)\mu(ds\,dy)\right]^{-1}.
\]
For ordinary Brownian motion on a positive time interval replace the kernel on $t<s$ by $p_{s-t}(y-x)/p_s(y)$ and extend symmetrically. If the resulting capacity is $\mathfrak M_\gamma$, the probability lies between $\mathfrak M_\gamma$ and $2\mathfrak M_\gamma$. Both constants are optimal already for planar Brownian motion on products of intervals and disks.
\end{theoremb}

The rectangle condition justifies the integral at zero smoothing. Fix an admissible $\mu$ and $\gamma<s<\min(q,d)$. Write $P_\epsilon=p_{\epsilon^2+|t-u|^{2H}}(x-y)$. The annular estimate in Section~\ref{sec:contact.2} gives
\[
 W_s(\mu)=\sup_{0<\epsilon\le1}\iint P_\epsilon
                     (1+|x-y|^{-s})\,d\mu\,d\mu<\infty .
\] Thus, uniformly in $0<\epsilon\le1$,
\[
 \iint_{|x-y|\le\delta}P_\epsilon\,d\mu\,d\mu
 \le\delta^s \iint P_\epsilon |x-y|^{-s}\,d\mu\,d\mu
 \le\delta^s W_s(\mu).
\]
The same estimate up to a fixed factor applies to the Martin kernel on the bounded box. A diffuse time marginal alone permits the behavior in Example~\ref{ex:cantor}. Both $q$ and $C_\mu$ may depend on $\mu$. Only the unweighted energy is minimized.

Khoshnevisan and Xiao \cite[Problem P3]{KX} asked for a quantitative comparison with Martin capacity. He \cite[Theorem 1, p.~2]{He} obtained a factor-two answer for the strict tail on compact products by averaging Martin capacities of targets intersected with repeated random percolation probes. Our Brownian comparison is a single variational formula on $G$ itself. We prove its upper bound by accumulating the dyadic content of labels already seen and stopping at its successive levels. Section~\ref{sec:tails} proves Theorem~B, including sharpness in this normalization.

For general labels, Section~\ref{sec:contact} first transfers expected capacities through independent tree percolation. This gives a rectangle covering formula for the essential supremum of the spatial intersection dimension. Lee and Xiao \cite[after Corollary 1.5]{LX} ask about the role of the two factor dimensions and the parabolic product dimension in an energy formula. We separate the integral in their question from the random dimension it was intended to describe. A pair of examples shows that those three dimensions do not determine the latter. Section~\ref{sec:packing} gives a different test for packing dimension. The same measure can now use different subsequences of favorable scales at different points. In particular, for nonempty Borel $F$ and $Hd<N$ we obtain
\[
 \operatorname*{ess\,sup}\dim_P\big((B^H)^{-1}(F)\cap D\big)
                          =N-Hd+H\dim_P F .
\]
For $Hd\ge N$, a tail of local energies replaces the local mass. This yields strictness examples for the bound of Bierm\'e, Lacaux and Xiao \cite[Remark 2.9]{BLX}. See also \cite[Questions 7.4--7.5]{Xsurvey} and \cite[Section 4.4]{Xrecent}. Appendix~\ref{sec:conditional} gives a limit formula for the exact joint law of the two dimensions conditional on a hit.

\subsection{A nonlinear application}

\begin{theoremc}[Stochastic heat systems]
Let $U$ solve
\[
 \partial_t U=\tfrac12\partial_{xx}U+b(U)+\sigma(U)\dot W
\]
on the line, with $d$ independent space-time white noises, bounded deterministic Borel initial data, bounded Lipschitz coefficients and $\sigma\sigma^\top\ge cI_d$ for $c>0$. For a space-time rectangle $D=[a,b_0]\times[c_0,c_1]$ with $0<a<b_0$ and $c_0<c_1$,
\[
 \mathbb P\{U(D)\cap F\ne\varnothing\}\asymp\operatorname{Cap}_{d-6}(F)
 \qquad(F\subset[-M,M]^d\ \text{Borel}).
\]
The result holds on a compact interval with Neumann conditions including at the endpoints, and with Dirichlet conditions for interior rectangles.
\end{theoremc}

For smooth uniformly elliptic systems Dalang, Khoshnevisan and Nualart \cite{DKN} obtained hitting estimates with a loss in the exponents. Dalang and Pu \cite{DP} proved the capacity lower estimate and a sharp two-point density bound. Dalang, Nualart and Pu \cite[Theorem 2.1]{DNP} give the Hausdorff upper bound for independent copies of a scalar solution with bounded derivatives through order three. At $d=6$, Dalang, Mueller and Xiao \cite{DMXN} proved polarity of almost every point allowing degenerate noise. An announcement of all-point polarity \cite{LXwithdraw} was withdrawn. Zhao \cite[Theorem 1, p.~2]{Zhao} proves the critical logarithmic capacity bounds for the line and the interior of a Neumann interval, as well as critical bounds for fixed-time and fixed-space sections. His upper bound requires ellipticity only on the target.

The new full-rectangle upper estimate of interest here is for $d>6$. In a local translation argument, Zhao controls actual increments and the Gaussian translation scores along initial segments of scales \cite[Lemma 4, pp.~6--7]{Zhao}. The supercritical weights $2^{j(d-6)}$ require control on sparse scale lists. We prove a simultaneous estimate for a visit and large prediction errors along any prescribed list. The volume cost of a visit must survive this estimate intact. We obtain it by a white noise change of law and one-point density estimates uniform up to polynomial losses under deterministic tilts. A stopping rule on the dyadic tree of values then bounds the sum over the lists by the total mass of disjoint cubes. This yields an energy estimate for any selection and a localized version giving both inverse-image dimension tails. Sections~\ref{sec:densities} and~\ref{sec:heat} contain the proofs. In particular, for a nonempty bounded $\beta$-Ahlfors regular target of codimension $a=d-\beta<6$, Corollary~\ref{cor:heatregular} shows that the Hausdorff and packing dimensions of the inverse image have common essential supremum $\min(2-a/4,3-a/2)$ and attain it together with positive probability.

\paragraph{Guide to the proofs.}
Theorem~A follows from Sections~\ref{sec:graph}--\ref{sec:applications}. Theorem~B also uses Sections~\ref{sec:contact}--\ref{sec:tails}. Section~\ref{sec:diagonal} can be read separately for the role of regularization. The proof of Theorem~C starts in Section~\ref{sec:densities} and continues in Sections~\ref{sec:heat.1}--\ref{sec:heat.3} and~\ref{sec:heat.5}. For inverse images, Section~\ref{sec:heat.4} combines the local heat-system estimate with the measure tests of Section~\ref{sec:packing}. Section~\ref{sec:heat.6} evaluates those tests.

\paragraph{Conventions.}
We work with continuous versions and completed probabilities. For analytic sets in Polish spaces we use universal measurability and the Jankov--von Neumann selection theorem \cite[Sections 18, 21]{Kechris}. We use Frostman's energy criterion for the Hausdorff dimension of analytic sets and the countably stabilized upper box definition of packing dimension \cite{Mattila}. We write $\|\cdot\|_p$ for the $L^p$ norm and $|\cdot|$ for the Euclidean norm or Lebesgue measure. Positive constants $c,C$ may change from line to line.

\section{A two-sided estimate for Gaussian graphs}\label{sec:graph}

We begin with the general theorem. The parameter coordinates can have different scales. We require a lower prediction variance in each direction, even after observing the entire half-box behind the predicting hyperplane.

\subsection{Hypotheses and statement}\label{sec:graph.1}

Take a compact parameter box $D\subset\mathbb R^N$. Use scales $r_j=2^{-j}$ and side lengths $\ell_{i,j}$, $1\le i\le N$, $j\in\mathbb Z$, with
\begin{equation*}
0<a\le \ell_{i,j+1}/\ell_{i,j}\le b<1/2.
 \tag{1}\label{eq:1}
\end{equation*}
Only small scales matter. Finite initial adjustments and geometric extension to the left are allowed. Define $\rho_i(0)=0$ and $\rho_i(u)=r_j$ for $\ell_{i,j+1}<|u|\le\ell_{i,j}$. Put $\rho(t-s)=\max_i\rho_i(t_i-s_i)$. Constant rescalings of $u$ change $\rho_i(u)$ by bounded factors. In the power case $\ell_{i,j}=2^{-j/H_i}$, one can use $\rho(t-s)^2=\sum_i|t_i-s_i|^{2H_i}$ throughout the capacity test.

Let $X$ be a continuous centered $\mathbb R^d$-valued Gaussian field on $D$. Assume the following uniform bounds, using matrix order for variances.

\begin{enumerate}[label=\textup{(G\arabic*)}]
\item $cI\le\operatorname{Var}X(t)\le CI$ and $\|X(t)-X(s)\|_2\le C\rho(t-s)$.
\item For each coordinate $i$, sign $\eta=\pm1$ and cut $u$, put $\mathcal F_{i,\eta,u}=\sigma(X(v):v\in D,\ \eta v_i\le u)$. For $\eta s_i>u$,
   \begin{equation*}
\operatorname{Var}(X(s)\mid\mathcal F_{i,\eta,u})
       \ge c\rho_i(\eta s_i-u)^2 I
   \tag{2}\label{eq:2}
\end{equation*}
   whenever the cut lies in the range of $\eta v_i$ on $D$.
\end{enumerate}

Increments at different scales may be arbitrarily correlated subject to these hypotheses. For instance, on $[1,2]$ the process $B^H(t)+Z|t-3/2|^H$ with independent standard normal $Z$ satisfies the two hypotheses. For (2) enlarge the observations by $Z$ and use the fractional Brownian motion (fBm) bound in Section~\ref{sec:applications.4}. The $k$ normalized increments from $3/2$ to $3/2+2^{-j/H}$ contain the same summand $Z$, so their covariance norm is at least $k$.

For variance $v>0$ write
\begin{equation*}
p_v(z)=(2\pi v)^{-d/2}\exp(-|z|^2/(2v)).
 \tag{3}\label{eq:3}
\end{equation*}
For finite positive measures on $D\times\mathbb R^d$ define
\begin{equation*}
\begin{split}
 E_\epsilon(\mu)&=\iint p_{\epsilon^2+\rho(t-s)^2}(x-y)
      \,\mu(dt\,dx)\mu(ds\,dy),\\
 E(\mu)&=\sup_{0<\epsilon\le1} E_\epsilon(\mu),\qquad
 \mathcal C(G)=\big[\inf_{\mu\in\mathcal P(G)} E(\mu)\big]^{-1}.
 \end{split}
 \tag{4}\label{eq:4}
\end{equation*}
Here $\mathcal P(G)$ consists of probabilities carried by $G$, and $1/\infty=0$. This regularization includes equal times and near-diagonal pairs. For instance on a single time slice it gives the squared $L^2$ norm of the spatial density, infinite for measures without such a density, by Plancherel.

\begin{theorem}[Gaussian graphs]\label{thm:graph}
For every Borel $G\subset D\times[-M,M]^d$,
\begin{equation*}
\mathbb P\{\exists t\in D:(t,X(t))\in G\}\asymp \mathcal C(G).
 \tag{5}\label{eq:5}
\end{equation*}
The constants depend only on the displayed data, $D,M$ and the scales. More precisely, for any random subprobability $\nu$ carried by the graph and $\mu=\mathbb E\nu$, even without the spatial box restriction,
\begin{equation*}
E(\mu)\le C\|\mu\|.
 \tag{6}\label{eq:6}
\end{equation*}
\end{theorem}
All selections use completed measures. The result also holds for analytic targets by analytic selection and compact restriction. For unbounded targets the positivity test follows by exhaustion.

We call the coordinates of $D$ time coordinates even when they include spatial parameters. For a point $z=(t,x)$ on the graph, separate another parameter $s$ from $t$ in a coordinate in which their distance has the right scale. At a cut just beyond $t$ the field at $t$ is observed. When the prediction of $X(s)$ is close to this value, conditional occupation controls an energy contribution. These terms will be summed by Doob's inequality.

For the other terms we work at a fixed positive smoothing width. Let $K$ be the best constant in the smoothed version of (6), using the positive form constructed below. A large prediction imposes a Gaussian tail event. On that event we bound the energy by a small multiple of $K$ times the mass. To use this one-scale estimate, we square the exceptional sum and charge each pair of scales to the coarser cell. The charges are summable against the very energy to be bounded.

\subsection{Comparing heat kernels of different widths}\label{sec:graph.2}

For a kernel $P$ write $\langle\mu,\nu\rangle_P=\iint P(z,z^\prime)\,\mu(dz)\nu(dz^\prime)$. Its diagonal value is the quadratic form of $P$. Comparison of the forms is crucial because pointwise comparison fails in the tails. There is a continuous function $\Psi\asymp\rho^2$ such that for each fixed $A>0$ the kernels
\begin{equation*}
P_{\epsilon,A}((t,x),(s,y))=p_{\epsilon^2+A\Psi(t-s)}(x-y)
\end{equation*}
are positive semidefinite and their quadratic forms on finite measures are comparable to those for $A=1$, uniformly in $\epsilon>0$. For a fixed measure the forms built from $\Psi$ increase as $\epsilon\downarrow0$. We pass to (4) by uniform comparison at each width. For \emph{positive} measures we can likewise use any function comparable to $\rho^2$. Indeed the corresponding Gaussian is bounded above and below by constant multiples of $P_{\epsilon,A}$ with respectively large and small fixed $A$. The same comparison works at each fixed $\epsilon$.

Take $\Psi(h)=\sum_i\psi_i(h_i)$ with
\begin{equation*}
\psi_i(u)=\sum_{j\in\mathbb Z}4^{-j}
       (1-\exp(-u^2/(2\ell_{i,j}^2))).
\end{equation*}
On $\ell_{i,n+1}<|u|\le\ell_{i,n}$ the $n+1$ term gives the lower bound. For $j\le n$ the quadratic upper bounds sum geometrically with ratio at most $4b^2<1$ going backwards. This proves the comparison and local uniform convergence.

Suppress $i$. The characteristic function $e^{-\tau\psi(u)}$, $\tau>0$, is that of a centered normal with random variance
\begin{equation*}
V=\sum_j P_j\ell_j^{-2},\qquad P_j\ \text{independent Poisson of means }\tau4^{-j}.
\end{equation*}
The sum is positive and finite a.s. by the geometric bound at $-\infty$ and finite total intensity at $+\infty$. Denote the mixture density by $f_\tau$. Choose $m$ with $1\le\tau4^{-m}<4$. Then
\begin{equation*}
f_\tau(z)\asymp
 \begin{cases}
 \ell_m & |z|\le\ell_m^{-1},\\
 \ell_n\tau4^{-n}&\ell_n^{-1}\le |z|<\ell_{n+1}^{-1},\quad n\ge m.
 \end{cases}
 \tag{7}\label{eq:7}
\end{equation*}
For the first upper bound, the first occupied index among $m,m-1,\ldots$ occurs at $m-k$ with probability at most $C e^{-c4^k}$. On this event $V^{-1/2}\le a^{-k}\ell_m$. For the second use
\begin{equation*}
p_v^{(1)}(z)\le C|z|^{-1}\min(1,v/|z|^2)
\end{equation*}
for the one-dimensional normal. The probability of any jump above $n$ is at most $C\tau4^{-n}$, and $\mathbb E\sum_{j\le n}P_j\ell_j^{-2}\le C\tau4^{-n}\ell_n^{-2}$. For either lower bound use $n=m$ in the central region and the indicated $n$ elsewhere. One jump at $n$, none above, and total variance below $n$ at most $C\ell_n^{-2}$ have joint probability at least $c\tau4^{-n}$ by independence and Markov's inequality. The conditional density there is at least $c\ell_n$.

Thus $f_{A\tau}\asymp_A f_\tau$ since $m$ moves a bounded number of places. Fourier inversion in space expresses the form for $P_{\epsilon,A}$ as
\begin{equation*}
(2\pi)^{-d}\int e^{-\epsilon^2|\xi|^2/2}
 \int |\widehat\mu(\theta,\xi)|^2
     \prod_{i=1}^N f^{(i)}_{A|\xi|^2/2}(\theta_i)\,d\theta\,d\xi .
 \tag{8}\label{eq:8}
\end{equation*}
The null frequency $\xi=0$ may be omitted. Fubini holds at each positive $\epsilon$ by finite mass and the Gaussian factor. This proves all assertions, including the option of taking only $\epsilon=2^{-n}$ for $P_{\epsilon,1}$.

\paragraph{Cost of translating the graph.} Let $I_\epsilon$ denote the form for $P_{\epsilon,1}$. If $T_h(t,x)=(t,x+h(t))$ and $|h(t)-h(s)|\le L\rho(t-s)$, then for positive measures
\begin{equation*}
I_\epsilon((T_h)_*\mu)\le C(1+L)^C I_\epsilon(\mu).
 \tag{8a}\label{eq:8a}
\end{equation*}
Indeed put $v=\epsilon^2+\Psi(t-s)$ and $w=h(t)-h(s)$. Since $|w|\le CL\sqrt v$, the triangle inequality gives $p_v(z+w)\le C A^{d/2}p_{Av}(z)$ with $A$ a power of two comparable to $2+L^2$. In (8) increasing $\epsilon$ lowers the form. Increasing the coefficient of $\Psi$ from one to $A$ costs at most a fixed power of $A$ by iterating $f_{2\tau}\le C f_\tau$. This proves (8a), including the inverse translation.

\subsection{The lower bound}\label{sec:graph.3}

For a positive measure $\mu$ carried by the bounded box, put
\begin{equation*}
Y_\epsilon=\int p_{\epsilon^2}(X(s)-y)\,\mu(ds\,dy).
\end{equation*}
For $0<\epsilon\le1$,
\begin{equation*}
\mathbb E Y_\epsilon\asymp \|\mu\|,\qquad
 \mathbb E Y_\epsilon^2\le C E_\epsilon(\mu),
 \tag{9}\label{eq:9}
\end{equation*}
where $\|\mu\|$ denotes mass. Indeed, for $s\ne t$ choose a maximizing coordinate in $\rho(s-t)$ and a cut through $t$ facing $s$. By (2) the conditional covariance of $X(s)$ given $X(t)$ is bounded below by $c\rho(s-t)^2I$. Thus $(X(t),X(s)-X(t))$ has covariance comparable to $\operatorname{diag}(I,\rho(s-t)^2 I)$ by the Schur complement and the trace after scaling. Adding independent noises of variance $\epsilon^2 I$ to the two values before differencing makes the second block comparable to $(\epsilon^2+\rho^2)I$, also for $s=t$. The joint density is bounded by $C p_{C'(\epsilon^2+\rho^2)}(x-y)$. Section~\ref{sec:graph.2} compares the integrated bound to $E_\epsilon$ for the coefficient of $\rho^2$. For the enlarged coefficient of $\epsilon^2$ use monotonicity in (8), taking $C'\ge1$. The second moment bound holds with no spatial restriction.

For a probability supported on a compact subset of $G$, the second moment inequality gives probability at least $c/E(\mu)$ of $Y_\epsilon\ge c_0>0$. On paths missing that compact set, continuity gives $Y_\epsilon\to0$. Take a limsup along dyadic $\epsilon$. Restriction to compact subsets of mass tending to one and renormalization give the lower bound for $G$.

\noindent We now prove the upper estimate. In the rest of this section constants are independent of the position of the target in value space.
\subsection{The best constant and the cost of an exceptional event}\label{sec:graph.4}

Fix $m\ge1$, $\epsilon=r_m$, and abbreviate $I=I_\epsilon$, $P=P_{\epsilon,1}$. Define
\begin{equation*}
K=K_\epsilon=\sup_{\nu}\frac{I(\mathbb E\nu)}{\mathbb E\|\nu\|},
\end{equation*}
over random subprobabilities of positive expected mass carried by the graph, allowing any realization of the given field law. Thus $0<K\le C\epsilon^{-d}$. No spatial cutoff is imposed in this supremum. We will obtain a bound independent of $m$ by using $K_\epsilon$ itself on smaller measures. We keep the smoothing width fixed throughout this argument. Denote one such mean by $\mu$, its mass by $p$. Every deterministic restriction or thinning $0\le f\le1$ satisfies $I(f\mu)\le K\|f\mu\|$ by using $f\nu$.

\paragraph{A single Gaussian variable.} Suppose $\nu$ vanishes outside $\{U\ge R\}$, where $U$ is centered jointly Gaussian with the field, $\operatorname{Var}U\le1$, $R\ge1$. Then
\begin{equation*}
I(\mu)\le C e^{-cR^2}Kp .
 \tag{9a}\label{eq:9a}
\end{equation*}
Indeed change probability by $D_R=\exp(RU-R^2\operatorname{Var}U/2)$. Under this law $X-h$ has the original field law with $h(t)=R\mathbb E[X(t)U]$. On $\{U\ge R\}$ the density $D_R\ge e^{R^2/2}$. Thus $e^{R^2/2}D_R^{-1}(T_{-h})_*\nu$ is a random subprobability on the translated graph. Its mean under the new law is $e^{R^2/2}(T_{-h})_*\mu$. Applying the definition of $K$ yields $I((T_{-h})_*\mu)\le e^{-R^2/2}Kp$. The metric upper bound gives $|h(t)-h(s)|\le CR\rho(t-s)$. Translation back costs a polynomial by (8a), proving (9a).

\paragraph{A family at one scale.} The same bound holds if $\nu$ vanishes outside $\{\sup_\lambda |U_\lambda|>R\}$ for a separable jointly Gaussian family centered with uniformly bounded variances and $L^2$ covering numbers $\le C u^{-C}$ for $0<u\le1$. Constants may depend on these bounds. Indeed take $2^{-l}$-nets from the family for $l\ge0$. For each member of a countable determining set, telescope along its approximants, converging a.s. by summable squared errors. Using thresholds whose sum is at most $R$, a violation requires either a level-zero value larger than $cR$ or a consecutive difference larger than $cR2^{-l/2}$ in absolute value. There are at most $C2^{Cl}$ relevant pairs at depth $l$ with standard deviations at most $C2^{-l}$. Partition the event by the first violating signed test in an enumeration. For the resulting means $\mu_i$ of masses $p_i$, (9a) gives $I(\mu_i)\le b_i Kp_i$ with $\sum_i b_i\le C e^{-c'R^2}$ for sufficiently large $R$. The triangle inequality for $\sqrt I$ and Cauchy--Schwarz give $I(\sum_i\mu_i)\le K(\sum_i b_i)(\sum_i p_i)$. This argument concerns one parameter neighborhood and uses no joint tail estimate across different scales.

\subsection{Measuring the energy near a contact}\label{sec:graph.5}

Set $\delta=a/16$ with $a$ from (1). At level $j$ partition the parameter coordinates into dyadic intervals of lengths in $(\delta\ell_{i,j}/2,\delta\ell_{i,j}]$, clipped to $D$, and space into cubes of side $r_j$. Use nested half-open partitions with consistent endpoints. Write $C=B\times Q$ for a cell, $x_C$ for its spatial center, and $C_j(z)$ for the cell of $z$.

\paragraph{Uniform small-cell estimate.} For every such cell,
\begin{equation*}
\mu(C)\le\mathbb P\{\exists t\in\overline B:X(t)\in\overline Q\}
                       \le C_0 r_j^d.
 \tag{10}\label{eq:10}
\end{equation*}
For $t_B\in\overline B$ regress $X(t)=G(t)U+Y(t)$ on $U=X(t_B)$, with $Y$ independent of $U$. Regressing the increment and using the uniform inverse covariance bound gives $\|G(t)-I_d\|\le Cr_j$ on $\overline B$. Also $Y(t_B)=0$, and $W=1+r_j^{-1}\sup_{\overline B}|Y|$ has bounded $d$th moment. Indeed on the rescaled box dyadic nets at depth $l$ have $O(2^{Nl})$ adjacent increments of $L^2$ norm $\le Cr_j2^{-\kappa l}$ for some $\kappa>0$ by (1), the metric upper bound and contraction under projection. Their maximum has $L^d$ norm $\le Cr_j2^{-\kappa l}\sqrt{1+l}$ by Gaussian tails, summable in $l$. A visit with $n\le|U|<n+1$ requires $|U-x_C|\le Cr_j(W+n+1)$. Given $Y$, bound the Gaussian density on this shell by $Ce^{-cn^2}$, multiply by the required volume, then sum and integrate. This gives (10) uniformly in $x_C$.

For each time cell $B$ let $S_j(B)$ consist of $s\in D$ for which there exists $t\in\overline B$ with
\begin{equation*}
|s_i-t_i|\le\ell_{i,j}\quad\text{for all }i,\qquad
        |s_i-t_i|\ge\ell_{i,j+1}\quad\text{for at least one }i.
\end{equation*}
Write $B^+$ for $\overline B$ enlarged inside $D$ by $\delta\ell_{i,j}$ on each side. For $v\in B^+$ and $s\in S_j(B)$ the distance $\rho(s-v)\asymp r_j$, and some coordinate separates $s$ from all of $\overline B$ by at least $a\ell_{i,j}/2$. Fix a sufficiently large $\lambda$ depending only on the field bounds and scales. Put
\begin{equation*}
w_j(C)=r_j^{-d}\int_{s\in S_j(B)}
       \exp(-\lambda|y-x_C|^2/r_j^2)\,\mu(ds\,dy),\qquad
 W_0(z)=\sum_{0\le j<m}w_j(C_j(z)).
\end{equation*}
In particular $w_j(C)\le C_1$ by (10) and summation of the spatial Gaussian tail over the grid. We first recover the energy from these weights. We then prove two localization estimates used together in the square expansion. Choose $\lambda$ large enough for (12) and for the conditional density lower bound in Section~\ref{sec:graph.6}. Both requirements involve only the field and scale constants. Next fix the small kernel coefficient $A$ below and the separation $h$ in (12). The prediction threshold $L$ will be chosen last.

\paragraph{Recovery of the energy.} We claim that $I(\mu)\le C(p+\int W_0\,d\mu)$. Indeed by Section~\ref{sec:graph.2} replace the kernel by $P_{\epsilon,A}$ for a sufficiently small fixed $A>0$. For a pair at $\rho=r_j$ with $\epsilon^2\le A r_j^2$, $j\ge0$, the variance is comparable to $A r_j^2$. The Gaussian is bounded by $C_A r_j^{-d}\exp(-\lambda|y-x_C|^2/r_j^2)$ for $C=C_j(t,x)$ by taking $A$ small enough. Pairs with $\rho>1$ cost $O(p^2)$. For remaining pairs $\rho\le C_A\epsilon$ use (10) at level $m$ on boundedly many time cells and sum the spatial tail. This costs $O_A(p)$ including equal times.

For each cell $C=B\times Q$ at level $j$ let
\begin{equation*}
\sigma_C(ds\,dy)=1_{B^+}(s)\exp(-|y-x_C|^2/r_j^2)\,\mu(ds\,dy).
\end{equation*}

\begin{lemma}[Sum over enlarged cells]\label{lem:enlarged}
Uniformly in $m$,
\begin{equation*}
\sum_{j<m,C}w_j(C)\big(\mu(C)+\|\sigma_C\|\big)\le C_2 I(\mu).
    \tag{11}\label{eq:11}
\end{equation*}
\end{lemma}
\begin{proof}
It suffices to use $\|\sigma_C\|$ since this dominates a constant times $\mu(C)$. For a pair of times in $B^+$ and $S_j(B)$ there are boundedly many possible $B$ and $j$ by separation. Summing the product of spatial Gaussians over $x_C$ costs at most $C\exp(-c|x-y|^2/r_j^2)$ by completing squares. Including $r_j^{-d}$, this is bounded by $C P_{\epsilon,A'}$ for a large fixed $A'$, since $\epsilon\le r_j$. Apply Section~\ref{sec:graph.2}.
\end{proof}

\begin{lemma}[Localization of finer scales]\label{lem:finer}
There is a fixed integer $h$ such that for $z\in C$ at level $j$,
   \begin{equation*}
\sum_{j+h\le l<m} w_l(C_l(z))\le C_3\int P(z,z')\,\sigma_C(dz').
       \tag{12}\label{eq:12}
\end{equation*}
\end{lemma}
\begin{proof}
Choose $h$ with $2b^h<\delta$. Each destination $z'=(s,y)$ in a term on the left has $s\in B^+$ and $\rho(s-t)\asymp r_l$ for $z=(t,x)$. Since $\epsilon\le r_l$, $P(z,z')\ge c r_l^{-d}\exp(-C|y-x|^2/r_l^2)$. The spatial weight at level $l$ is bounded by this last expression times $C'\exp(-|y-x_C|^2/r_j^2)$ for $\lambda$ sufficiently large, using $|x-x_{C_l(z)}|\le\sqrt d\,r_l$ and $|x-x_C|\le\sqrt d\,r_j$. Each destination occurs at boundedly many levels.
\end{proof}

All constants so far are independent of the large prediction threshold used next.

\subsection{Conditional means and exceptional cells}\label{sec:graph.6}

For each direction $e=(i,\eta)$ use all cuts $u=\sup_{v\in B_m}\eta v_i$ from finest time cells $B_m$. Let $\Pi_{e,u}$ be conditional expectation given $\mathcal F_{i,\eta,u}$ on the Gaussian linear span. For a level-$j$ time cell $B$ take $R_j(B)$ to be $\overline B$ enlarged inside $D$ by $2\ell_{i,j}$ on each side. It contains $S_j(B)$. Define
\begin{equation*}
H_{j,B}=\left\{\max_{e,u}\sup_{s\in R_j(B)}
           |\Pi_{e,u}(X(s)-X(t_B))|>Lr_j\right\}.
\end{equation*}
The threshold $L$ is large and fixed below. All cuts are deterministic. For each cut take a continuous version of the projected field, available by contraction and Gaussian moments. It agrees with $X$ on the observed part of $D$ by separability.

\paragraph{Uniformity in the number of cuts.} For any fixed $j,B$ the scalar coordinates in this supremum, divided by $r_j$, meet the one-scale hypotheses of Section~\ref{sec:graph.4} uniformly in $m$. Their variances are bounded. The metric upper bound and (1) give a time net of polynomial size in $1/v$ for normalized $L^2$ error $v$ uniformly under projection, as in (10). For a fixed net increment $U$ after normalization and fixed direction the projections form a nested sequence, hence for $u\le u'$
\begin{equation*}
\|\Pi_{e,u'}U-\Pi_{e,u}U\|_2^2
             =\|\Pi_{e,u'}U\|_2^2-\|\Pi_{e,u}U\|_2^2 .
\end{equation*}
Binning the bounded squared norms into intervals of length $v^2$ gives at most $C(1+v^{-2})$ representatives. Taking the union over net points, coordinates and directions proves the covering assertion.

\begin{lemma}[Energy on an exceptional cell]\label{lem:gain}
Let
\begin{equation*}
\beta_C=\mathbb E[1_{H_{j,B}}\nu|_C]
 \quad\text{and}\quad \Delta_L=C e^{-cL^2}.
\end{equation*}
For all sufficiently large $L$, uniformly in the cell, $j$ and $m$,
\begin{equation*}
 I(\beta_C)\le \Delta_L K_\epsilon\mu(C).
 \tag{13}\label{eq:13}
\end{equation*}
\end{lemma}
\begin{proof}
On $H_{j,B}$ at least one of the normalized scalar families just considered exceeds $L/\sqrt d$ in absolute value. Apply the family estimate of Section~\ref{sec:graph.4} to $1_{H_{j,B}}\nu|_C$, whose expected mass is at most $\mu(C)$. This retains the cell mass on the right even when the choice of $\nu$ depends on all predictions.
\end{proof}

\subsection{Proof of the selection estimate}\label{sec:graph.7}

Split $W_0$ pathwise as $W_{\rm good}+W_{\rm bad}$, a term being bad when $H_{j,B}$ occurs at its source.

\paragraph{Good terms.} For a realized graph point $z=(t,X(t))$, use for each direction the cut at the far endpoint of its finest cell facing that direction. For each $s\in S_j(B)$ choose a direction separating it from $B$ as in Section~\ref{sec:graph.5}. Its gap from the chosen cut is at least $a\ell_{i,j}/2$. By (2) and prediction from a point in the finest cell, the conditional covariance of $X(s)$ lies between $cr_j^2 I_d$ and $Cr_j^2 I_d$. On a good term the conditional mean is within $2Lr_j$ of $X(t)$ since the projected field agrees with $X$ at $t$. Thus at $y$ the conditional density after convolution with $p_{\epsilon^2}$ is at least
\begin{equation*}
c_L r_j^{-d}\exp(-\lambda|y-x_C|^2/r_j^2).
\end{equation*}
Here $\lambda$ can be chosen independently of $L$ by bounding the square of a sum by twice the sum of squares. Conditional density formulas under the integral defining $Y_\epsilon$ hold for $\mu$-almost every destination simultaneously for the finite list of cuts by Fubini. The bound on the projected field holds for all possible observed source points. Each destination is used at boundedly many levels by separation, so
\begin{equation*}
W_{\rm good}(z)\le C_L\sum_e\max_u\mathbb E(Y_\epsilon\mid\mathcal F_{i,\eta,u}).
\end{equation*}
Doob's $L^2$ inequality for each direction, (9), and $\mathbb E\|\nu\|^2\le p$ give
\begin{equation*}
\mathbb E\int W_{\rm good}\,d\nu\le C_L\sqrt{p I(\mu)}.
\end{equation*}

\paragraph{Bad terms.} On a pair of levels $j\le l$ keep the exceptional indicator only at $j$. In particular the expectation at the coarser cell integrates the finer weights against $\beta_C$ even if the two exceptional events coincide. With $l<j+h$ we can discard both indicators. Each coarse weight then occurs with at most $h$ bounded partners, giving a total at most $C\sum_{j,C}w_j(C)\mu(C)\le C I(\mu)$ by Lemma~\ref{lem:enlarged}. For $l\ge j+h$ use Lemma~\ref{lem:finer} before estimating the individual cell contributions. This gives
\begin{equation*}
\begin{aligned}
 \mathbb E\int W_{\rm bad}^2\,d\nu
 &\le C I(\mu)+2\sum_{j,C} w_j(C)
        \int\sum_{j+h\le l<m} w_l(C_l(z))\,\beta_C(dz)\\
 &\le C I(\mu)+C\sum_{j,C}w_j(C)\sqrt{I(\beta_C) I(\sigma_C)}\\
 &\le C I(\mu)+C\sqrt{\Delta_L}K
            \sum_{j,C}w_j(C)\sqrt{\mu(C)\|\sigma_C\|}\\
 &\le C(1+\sqrt{\Delta_L}K) I(\mu).
 \end{aligned}
\end{equation*}
Indeed (12) produces the mixed form $\langle\beta_C,\sigma_C\rangle_P$. Apply Cauchy--Schwarz in (8), then Lemma~\ref{lem:gain} and $I(\sigma_C)\le K\|\sigma_C\|$ since $\sigma_C$ is a deterministic thinning of $\mu$. Finally $2\sqrt{\mu(C)\|\sigma_C\|}\le\mu(C)+\|\sigma_C\|$, so (11) sums the result without a factor depending on the number of levels. All constants outside $\Delta_L$ here are independent of $L,m$.

Cauchy--Schwarz for the measure $\mathbb P(d\omega)\nu_\omega(dz)$, the good-term bound and Section~\ref{sec:graph.5} now give
\begin{equation*}
I(\mu)\le C p+C_L\sqrt{p I(\mu)}
          +C\Delta_L^{1/4}\sqrt{Kp I(\mu)} .
\end{equation*}
For the chosen candidate write $R=I_\epsilon(\mu)/p$. Dividing by $p$ gives
\[
 R\le C_0+C_L\sqrt R+C_1\Delta_L^{1/4}\sqrt{K_\epsilon R},
 \qquad 0<R\le K_\epsilon<\infty .
\]
Here $C_0,C_1$ are independent of $L,m$ and $C_L$ is independent of $m$. Bound $R$ on the right by $K_\epsilon$ and then take the supremum on the left over all candidates at the same width. This requires no maximizer and yields
\[
 K_\epsilon\le C_0+C_L\sqrt{K_\epsilon}
                 + C_1\Delta_L^{1/4}K_\epsilon .
\]
Fix $L$ with $C_1\Delta_L^{1/4}\le1/2$. Since $K_\epsilon$ is finite at this width, $C_L\sqrt{K_\epsilon}\le K_\epsilon/4+C_L^2$ gives
\[
              \sup_{m\ge1}K_{2^{-m}}\le4(C_0+C_L^2)<\infty .
\]
Only now let $m\to\infty$. For each fixed $\mu=\mathbb E\nu$, comparison at each width followed by monotonicity in (8) gives
\[
 E(\mu)\le C\sup_{0<\epsilon\le1} I_\epsilon(\mu)
   = C\lim_{m\to\infty} I_{2^{-m}}(\mu)
   \le C'\,\mathbb E\|\nu\|.
\]
This proves (6).

For the hitting event of an analytic target, the relation between paths and successful parameters is analytic on a product of Polish spaces. Jankov--von Neumann selection gives a universally measurable successful point. Take $\nu$ the point mass there and zero on failure. Normalizing $\mu$ by the success probability proves the upper bound in (5).\qed

\section{Spatial capacities and examples}\label{sec:applications}

Use the hypotheses of Theorem~\ref{thm:graph}. Every comparison below is uniform over Borel targets in a fixed bounded box. For unbounded targets use countable exhaustion for positivity.

\subsection{From space-time to space or time}\label{sec:applications.1}

For Borel $E\subset D$, $F\subset\mathbb R^d$ and Borel drift $f:E\to\mathbb R^d$, take
\begin{equation*}
G=\{(t,x): t\in E,\ x+f(t)\in F\}.
\end{equation*}
Then $\mathbb P\{(X+f)(E)\cap F\ne\varnothing\}\asymp\mathcal C(G)$ for bounded $G$. Equivalently use measures on $E\times F$ and replace $x-y$ by $x-y-f(t)+f(s)$ in (4). If $|f(t)-f(s)|\le C\rho(t-s)$, one may omit the drift in the energy. Sandwich the shifted Gaussians by centered ones of two fixed widths using the triangle inequality and apply Section~\ref{sec:graph.2}. This covers the critical regularity considered in \cite{EH}. The comparison constants then depend on the drift bound and modulus.

\begin{proposition}[Regular parameter sets]\label{prop:spatial} Suppose $E$ carries a probability $\lambda$ with
\begin{equation*}
\lambda\{s:\rho(t-s)\le r_j\}\asymp V_j\quad(t\in E,\ j\ge0),
 \qquad V_{j+k}\le C 2^{-\kappa k}V_j\quad(k\ge0)
\end{equation*}
for positive $V_j$ and some $\kappa>0$. Then
\begin{equation*}
\mathbb P\{X(E)\cap F\ne\varnothing\}\asymp \operatorname{Cap}_{K}(F),
 \qquad K(u)=1+\sum_{j\ge0}V_j r_j^{-d}1_{\{u\le r_j\}}.
 \tag{14}\label{eq:14}
\end{equation*}
\end{proposition}
Indeed, with $\epsilon=r_m$, integrate $P_{\epsilon,1}$ in the second time variable against $\lambda$. Uniformly over the first time $t\in E$ the result is comparable to $K_m(|x-y|)$, the sum through $m$ including the constant. For the upper bound group times by $\rho=r_j$ for $j<m$ and $\rho\le r_m$ for the last term. Each term is bounded by $CV_j r_j^{-d}\exp(-c|x-y|^2/r_j^2)$. Beyond the last scale $r_j\ge |x-y|$, the Gaussian decay absorbs the geometric growth of $r_j^{-d}$ since $V_j$ is comparable to a decreasing sequence. For the lower bound fix $h$ so large that the annuli $r_{j+h}<\rho\le r_j$ have mass at least $cV_j$. Each annulus contributes at least a constant times $V_j r_j^{-d}$ when $|x-y|\le r_j$, and the overlap is at most $h$. The first annulus gives a uniform positive lower bound throughout the bounded target.

For any probability $\mu$ carried by $E\times F$, let $\nu$ be its spatial marginal and $\pi=\lambda\otimes\nu$. Both the mixed form $\langle\mu,\pi\rangle_{P_{\epsilon,1}}$ and the energy of $\pi$ are comparable to $I_{K_m}(\nu)$. Cauchy--Schwarz in the positive form gives the same lower bound for $\mu$. Conversely use $\pi$ itself. Taking the supremum in $m$ proves (14).

In a full nondegenerate box, normalized volume works with $V_j\asymp\prod_i\ell_{i,j}$ up to fixed initial factors. With powers $H_i$ and $Q=\sum_i1/H_i$, (14) gives $\operatorname{Cap}_{d-Q}$, including $d=Q$. More generally a $\beta$-regular parameter set in $\rho$, $\beta>0$, gives $\operatorname{Cap}_{d-\beta}$. For one time parameter and Euclidean $\beta$-regular $E$ the exponent is $d-\beta/H$.

\paragraph{Regular spatial sets.} If $F$ carries a $\gamma$-regular probability $\nu$ ($0\le\gamma\le d$, uniform ball masses comparable to $r^\gamma$ for $x\in F$, $0<r\le1$), then for arbitrary $E$ the answer is the capacity on $E$ with kernel $1+\rho(t-s)^{-(d-\gamma)}$, interpreted as constant for $\gamma=d$. Indeed integrate $P_{\epsilon,1}$ in $y$ against $\nu$. The ball of radius $\epsilon+\rho$ gives the lower bound and concentric doubled annuli give the upper bound, both comparable to $(\epsilon+\rho)^{\gamma-d}$ on the bounded domain. Apply the same mixed-form argument with the temporal marginal. In particular taking $F$ a point gives the exact time-set capacity, with exponent $Hd$ for the isotropic fractional Brownian field. Both reductions apply to drifts with the preceding modulus.

\subsection{Stability under independent Gaussian perturbations}\label{sec:applications.2}

Let $X$ satisfy the graph hypotheses and $Y$ be any independent centered Gaussian field on the same parameter box with bounded marginal variances and $\|Y(t)-Y(s)\|_2\le C\rho(t-s)$. Take continuous modifications. Then $X+Y$ satisfies the same hypotheses. For the directional variance lower bound enlarge the observations to the observed half of $X$ together with all of $Y$. By independence the remaining conditional variance at the prediction point is that for $X$. The metric upper bound and marginal bounds follow directly.

Consequently on bounded boxes the probabilities of hitting \emph{any} Borel space-time relation for $X$ and $X+Y$ are comparable. The same is true for the dimension tails of Section~\ref{sec:tails} for any common Borel label, with constants independent of the threshold. This includes highly correlated perturbations across arbitrarily many scales and requires only the $L^2$ modulus for $Y$.

\subsection{Regular variation and the point-polarity conjecture}\label{sec:applications.3}

The following criterion in particular resolves \cite[Conjecture 1.7]{HLX}. It only needs the local bounds in their assumptions.

\begin{corollary}[Regularly varying scales]\label{cor:HLX}
Let $X$ be a continuous centered Gaussian field on $\mathbb R^N$ with $d$ independent identically distributed coordinates. Suppose each has positive variance off zero, canonical metric at most $C\sigma(|h|)$ for $|h|\le\delta_0$, and
\begin{equation*}
\operatorname{Var}\big(X_1(t)\mid X_1(s):u\le |s-t|\le\delta_0\big)
       \ge c\sigma(u)^2,\qquad 0<u\le |t|\wedge\delta_0 .
\end{equation*}
Here $\sigma$ is positive on $(0,\delta_0]$, continuous, nondecreasing and regularly varying at zero of index $0<H<1$. For each $z\in\mathbb R^d$,
\[
 \mathbb P\{X(t)=z\text{ for some } t\ne0\}=0
 \quad\Longleftrightarrow\quad
 \int_0^{\delta_0}\frac{u^{N-1}}{\sigma(u)^d}\,du=\infty .
\]
\end{corollary}
\begin{proof}
Take $\sigma(\ell_j)=r_j$ at small scales, identical in all coordinates. Monotonicity and regular variation give $\ell_{j+1}/\ell_j\to2^{-1/H}$ by bracketing between any two fixed ratios on opposite sides of this value. Thus (1) holds after extending the fine scales, and $\rho(h)\asymp\sigma(|h|)$ locally.

Work on boxes of diameter smaller than both $\delta_0$ and their distance from zero. The observed half-box in (2) lies in the indicated annulus with $u$ equal to the coordinate separation from the cut. Conditioning on this smaller set gives (2). On each such box we obtain the entire graph theorem and (14) with $V_j\asymp\ell_j^N$. Larger compact boxes away from zero can be covered by finitely many small boxes for the upper bound, and contain one such box for the spatial lower bound when they have interior.

In particular the singleton energy is comparable to
\begin{equation*}
1+\sum_{j\ge j_0}\ell_j^N r_j^{-d}
 \asymp 1+\int_0^{\delta_0} \frac{u^{N-1}}{\sigma(u)^d}\,du .
\end{equation*}
Integrate over $(\ell_{j+1},\ell_j]$ to see the comparison. Countably many boxes cover $\mathbb R^N\setminus\{0\}$. The spatial criterion on boxes now gives the equivalence.
\end{proof}
In particular this applies under Assumptions 1.1--1.3 of \cite{HLX}, without using stationarity of increments in the proof. For example at $Hd=N$ and $\sigma(u)=u^H(\log(1/u))^{1/d}(\log\log(1/u))^\theta$ near zero, the threshold is $\theta\le1/d$. The criterion also allows oscillating slowly varying factors subject to the stated assumptions.

\subsection{Fractional Brownian fields}\label{sec:applications.4}

\paragraph{Isotropic fBm.} For the $(N,d)$ field with independent coordinates and scalar covariance
\begin{equation*}
(|t|^{2H}+|s|^{2H}-|t-s|^{2H})/2
\end{equation*}
on any compact box avoiding zero, use $H_i=H$. The spectral measure is $c_{N,H}|\xi|^{-N-2H}d\xi$, as follows by rotation and scaling of the squared increment integral (integrable at zero and infinity for $0<H<1$). For (2), center a smooth unit-height bump at $s$ with support radius $h$ equal to half the smaller of the cut separation and the distance to zero. Pair
\begin{equation*}
e^{is\cdot\xi}-1-\sum_l a_l(e^{iv_l\cdot\xi}-1)
\end{equation*}
against its Fourier inversion density. The integral equals one for observed $v_l$. The squared norm of the density with reciprocal spectral weight is $C h^{-2H}$ by scaling. Cauchy--Schwarz and the closed Gaussian span give (2) since $h$ is at least a box-dependent multiple of the cut separation. Thus for a full box with interior,
\begin{equation*}
\mathbb P\{X(D)\cap F\ne\varnothing\}
                         \asymp\operatorname{Cap}_{d-N/H}(F).
\end{equation*}
This settles the fBm case of the comparison in Theorem~A. Countable exhaustion by boxes away from zero gives the whole-space criterion with the deterministic parameter origin omitted. This addresses the question following Corollary 3.1 of \cite{X99} for all $N$ and the critical logarithmic case in Question 7.4 and Remark 7.7 of \cite{Xsurvey}.

\paragraph{Fractional Brownian sheet.} On a compact box in $(0,\infty)^N$ take the product of the $N$ one-dimensional scalar covariances with exponents $H_i$, independently in $d$ coordinates. The representing vector is $g(t)=\bigotimes_i g_i(t_i)$ in the tensor product of the one-parameter Gaussian Hilbert spaces. All factor norms are bounded above and below. For a cut in $i$, the observed span is contained in the tensor product of the observed one-dimensional span in $i$ with all remaining spaces. The preceding bump estimate on factor $i$ proves (2).

Telescoping $g(s)-g(t)$ one factor at a time bounds the norm of the difference by $C\sum_i|s_i-t_i|^{H_i}$. Thus the full-box answer is $\operatorname{Cap}_{d-\sum_i1/H_i}(F)$ and arbitrary space-time targets use (4).

\paragraph{Intersections.} For two independent fields satisfying the graph hypotheses, $X(s)-Y(t)$ satisfies them on the product box with concatenated scales. For a cut in the first block, enlarge the data to the observed half of $X$ and all of $Y$, then use independence. The second block is symmetric. In particular, for arbitrary Borel $E_1,E_2$ the probability of a common value is comparable to capacity on $E_1\times E_2$ with kernel
\begin{equation*}
1+\big(\rho_X(s-s')+\rho_Y(t-t')\big)^{-d}.
\end{equation*}
For two restrictions of the \emph{same} isotropic fBm to disjoint compact boxes avoiding zero the conclusion is unchanged. For the variance bound and (2), further cap the bump radius at half the gap between the boxes, so it kills every evaluation in the other box. The metric upper bound follows by the triangle inequality. Countably many such pairs of boxes test double points with distinct nonzero parameters.

\subsection{Linear stochastic heat equation}\label{sec:applications.5}

For coupled multiplicative noise see Theorem~C.

For $d$ independent copies of the solution of $\partial_t U=\partial_{xx}U+\dot W$ on the line, with space-time white noise and zero initial data, take a compact space-time rectangle with positive lower time endpoint. The exponents are $1/4$ in time and $1/2$ in space. In particular the spatial test over a rectangle with interior is $\operatorname{Cap}_{d-6}$, logarithmic in dimension six.

Indeed the representing kernel in $(v,z)$ is $1_{\{0<v<t\}}G_{t-v}(x-z)$, with $G$ the heat kernel for $\partial_{xx}$. The variance is $c\sqrt t$. For increments first allow all $v<t$ and take the difference before squaring. Spatial Fourier transform followed by temporal Plancherel gives, up to normalization, the spectral increment norm for
\begin{equation*}
\frac{d\tau\,d\xi}{\tau^2+\xi^4}.
\end{equation*}
For fixed $\xi\ne0$ this is the transform of the translated one-sided exponential with decay $\xi^2$, with the squared modulus taken after differencing. The spectral measure integrates in $\xi$ to $C|\tau|^{-3/2}d\tau$ and in $\tau$ to $C|\xi|^{-2}d\xi$. Thus the two coordinate increment variances are bounded by $C|\Delta t|^{1/2}$ and $C|\Delta x|$. Restricting to $v>0$ can only lower these variances. These metric bounds give a continuous modification.

For a cut with gap $u$ in coordinate $i$, take $r=c_0 u^{H_i}$ and a smooth bump $\varphi$ of height one centered at the prediction point with widths $r^4,r^2$, supported above time zero and off the observed half-box. A small fixed $c_0$ suffices. The noise test function $(\partial_t-\partial_{xx})\varphi$ has squared norm $O(r^{-2})$. Pairing with the representing kernel at any point gives the value of $\varphi$ there by the heat equation. Cauchy--Schwarz as in Section~\ref{sec:applications.4} gives (2).

\section{The time diagonal in thermal energy}\label{sec:diagonal}

The next distinction is important for both hitting and dimension. In a normal kernel the ratio of spatial distance to the standard deviation can tend to infinity as both points coalesce. The integrand at positive time differences can then be tiny even for a probability concentrated on a very thin set. We spell this out for the versions of \cite{KX,LX} specified in the bibliography.
For compact $E\subset\mathbb R^N$, $F\subset\mathbb R^d$, take all probabilities $\mu$ on $E\times F$ with atomless time marginal. Consider the integral
\begin{equation*}
J_\gamma(\mu)=\iint
 \frac{\exp(-|x-y|^2/(c|s-t|))}{|s-t|^{d/2}|x-y|^\gamma}
 \,\mu(ds\,dx)\mu(dt\,dy),\qquad c>0,\quad\gamma\ge0 .
\end{equation*}
At $\gamma=0$ omit the last factor. Equal times have product measure zero. The following concerns this explicit integral with that class of measures.

\begin{proposition}[Dichotomy for the integral at zero smoothing]\label{prop:raw}
If both compact sets are uncountable, $\inf J_\gamma=0$ for every $\gamma\ge0$. If $E$ is countable there is no admissible probability. If $F$ is countable and $\gamma>0$ the integral is infinite. For countable nonempty $F$ at $\gamma=0$, finite energy is equivalent to positive $d/2$-Riesz capacity of $E$ by restriction to a spatial atom and by using one fixed spatial point in the converse direction.
\end{proposition}

\begin{proof}The countable cases follow by countable additivity and the indicated restriction. In the uncountable case take perfect subsets. Build a binary Cantor family of compact perfect subsets of $F$ with disjoint children and diameters tending uniformly to zero. Let $a_n>0$ be the minimum separation of siblings at depth $n$, starting at depth one. Given $\delta>0$ choose $b_n\downarrow0$ so small that
\begin{equation*}
\sup_{0<h\le b_n} h^{-d/2}a_n^{-\gamma}\exp(-a_n^2/(ch))\le\delta .
\end{equation*}
Build a binary family in $E$ whose depth-$(n-1)$ sets have diameter at most $b_n$, first shrinking the root. Such families exist by taking disjoint small relatively open neighborhoods in a perfect set and their relative closures. Push fair bits to the two limit points using the \emph{same} sequence. Both marginals are diffuse. Two independent sequences first differing at depth $n$ have spatial distance at least $a_n$ and time distance at most $b_n$. Hence $J_\gamma\le\delta$.
\end{proof}

\begin{example}[A polar product with finite energy at every exponent]\label{ex:cantor}
For $0<b<1/2$ put $f_b(\omega)=(1-b)\sum_{k\ge1}\omega_k b^{k-1}$ on $\{0,1\}^{\mathbb N}$ and let $C_b$ be its range. Set
\[
 E=1+C_{2^{-12}},\qquad F=C_{2^{-3}}e_1\subset\mathbb R^d .
\]
Let $\mu$ be the law of $(1+f_{2^{-12}}(\omega),f_{2^{-3}}(\omega)e_1)$ for a single sequence of independent fair bits. For Brownian motion $B$ in any dimension $d\ge1$,
\[
 J_\gamma(\mu)<\infty\quad\text{for every }\gamma\ge0,
 \qquad \mathbb P\{B(E)\cap F\ne\varnothing\}=0 .
\]
\end{example}
\begin{proof}
Two independent sequences first differ at digit $n$ with probability $2^{-n}$. Their $f_b$ values differ by between $(1-2b)b^{n-1}$ and $b^{n-1}$. Both marginals are therefore diffuse, and on this event
\[
 |t-s|\asymp2^{-12n},\qquad |x-y|\asymp2^{-3n},\qquad
 |x-y|^2/|t-s|\asymp2^{6n}.
\]
Consequently the same coupling works for every exponent, since
\[
 J_\gamma(\mu)\le C_\gamma\sum_{n\ge1}
             2^{(6d+3\gamma-1)n}\exp(-c'2^{6n})<\infty .
\]

For the hitting probability use depth $n$ in time and depth $2n$ in space. The resulting $2^{3n}$ rectangles have side lengths $r^2,r$ with $r=2^{-6n}$. For one such rectangle let $t_0$ be its left time endpoint and put $M=\sup_{0\le h\le r^2}|B(t_0+h)-B(t_0)|$. A hit requires $B(t_0)$ to lie within $r+M$ of the spatial center. Its density is uniformly bounded since $t_0\ge1$, and it is independent of the increments. Brownian scaling gives $\mathbb E(r+M)^d\le Cr^d$. Thus
\[
 \mathbb P\{B(E)\cap F\ne\varnothing\}
        \le C2^{(3-6d)n}\longrightarrow0 .
\]
\end{proof}
For a Brownian sheet use $E\times\{1\}^{N-1}$ as the time set. Its restriction to the line is Brownian motion and the Euclidean time differences are unchanged.

\subsection{Two finite integrals in the reverse order}\label{sec:finite}

In Example~\ref{ex:cantor} the spatial measure has dimension $1/3$, so its $1/2$-energy is infinite. To test the convolution inequality of Khoshnevisan and Xiao \cite[Proposition 4.2, (4.6)]{KX} with both sides finite, we change the spatial Cantor set and prefix the time code with $m$ zeros. One zero already gives a strict reversal.

\begin{example}[A finite comparison]\label{ex:finite}
In dimension one take $\kappa(z)=|z|^{-1/2}$, $\nu=\delta_0$, and $\sigma$ the standard normal law. Let $\mu_m$ be the law on $(1+C_{2^{-12}})\times C_{1/3}$ of
\[
 (t_m,x)=\big(1+2^{-12m}f_{2^{-12}}(\omega),\,f_{1/3}(\omega)\big),
                \qquad m=1,2,\ldots ,
\]
using the same fair bits. For two independent samples write $h=|t_m-t'_m|$ and $z=x-x'$. Then
\[
  0<\mathbb E[p_h(z)\kappa(z)]
     <\mathbb E[p_{1+h}(z)\kappa(z)]<\infty .
\]
The first expectation tends to zero with $m$, while the second stays bounded away from zero.
\end{example}

\begin{proof}
These data satisfy the hypotheses of \cite[Proposition 4.2]{KX}. Indeed $\kappa$ is lower semicontinuous and positive definite, as is seen by integrating $e^{-v z^2}v^{-3/4}$ over $v>0$ and dividing by $\Gamma(1/4)$. The two probability measures have nonnegative Fourier transforms, $\kappa*\nu=\kappa$, and $p_h*\sigma=p_{1+h}$. The required continuity off zero follows from these formulas.

At first disagreement $n$, which has probability $2^{-n}$, put $j=m+n-1$. Then $0<h\le2^{-12j}$ and $1\ge |z|\ge3^{-n}\ge3^{-j}$. In particular
\[
  1\le\mathbb E\kappa(z)\le \sum_{n\ge1}(\sqrt3/2)^n<\infty .
\]
For $0<h\le z^2$ the Gaussian density $p_h(z)$ increases in $h$. With $A=2^{12}/9$ we get
\[
 p_h(z)\le (2\pi)^{-1/2}2^{6j}e^{-A^j/2}
        < (4\pi)^{-1/2}e^{-1/2}\le p_{1+h}(z).
\]
The first bound decreases to zero for $j\ge1$, since the ratio of consecutive bounds is $64\exp(-(A-1)A^j/2)<1$ and the strict inequality already holds at $j=1$. As $j\ge m$ and $p_{1+h}\le(2\pi)^{-1/2}$, integration gives all the assertions.
\end{proof}

Thus (4.6) of \cite{KX} fails even under the finiteness assumption (4.8). The strict inequality is pointwise off the diagonals for this coupling. It persists on every truncation $\mathcal G(\eta)=\{h\wedge |z|\ge\eta\}$ of positive mass, contradicting (4.12) there.
For (4.16) of \cite{KX} we can even use a sum of two product measures satisfying (4.8). Fix $0<\eta<h_0\ll1$. At the centers $(1,0)$ and $(1+h_0,1)$ the cross terms satisfy $p_{h_0}(1)<p_{1+h_0}(1)$. Take the equal mixture of uniform probabilities on sufficiently small axis-parallel rectangles about these centers. Make each time diameter less than $\eta$ and the gaps in both coordinates greater than $\eta$. Then $\mathcal G(\eta)$ retains precisely the cross terms, with the same strict inequality by continuity. The full unsmoothed integral is finite as well, since $p_h(z)\kappa(z)\le C h^{-1/2}|z|^{-1/2}$ and the latter function is locally integrable in the two differences.

\subsection{Removing a spatial mollifier}\label{sec:mollifier}

We next test the last inequality in \cite[(3.23)]{LX} with the fixed coupling of Example~\ref{ex:cantor}. Put $\epsilon=2^{-6n}$. Let $\phi_{8\epsilon}$ be the convolution of two normalized ball indicators of radius $8\epsilon$, as in that paper. For $|w|\le2\epsilon$ the overlap of the balls contains a ball of radius $6\epsilon$, so $\phi_{8\epsilon}(w)\ge c\epsilon^{-d}$. On each of the $2^{3n}$ covering rectangles $R$ of Example~\ref{ex:cantor}, two points satisfy $h=|t-s|\le\epsilon^2$ and $|z|=|x-y|\le\epsilon$. For $h>0$ a centered normal with covariance $hI_d$ puts a fixed positive mass in the ball of radius $\epsilon$. Consequently for every probability $\mu$ on the product with diffuse time marginal,
\[
 \iint(\phi_{8\epsilon}*p_h)(z)\,d\mu\,d\mu
 \ \ge\ c\epsilon^{-d}\sum_R\mu(R)^2
 \ \ge\ c\,2^{(6d-3)n}\longrightarrow\infty .
\]
The normalization of $p_h$ in \cite{LX} changes only a constant. The fixed coupling has finite unsmoothed integral at $\gamma=0$, so this comparison fails for every width-independent constant. In the Brownian version of (4) the regularized kernel $p_{\epsilon^2+h}$ likewise exceeds $c\epsilon^{-d}$ on each rectangle. Fourier comparison at positive widths in Section~\ref{sec:graph.2} preserves this contribution.

\subsection{Consequences for hitting and dimension}\label{sec:scope}

\paragraph{Hitting.}
Example~\ref{ex:cantor} has compact factors, $|F|=0$, a diffuse time marginal and finite $J_0$ at $c=2$. Yet its hitting probability is zero, also on a slice of the Brownian sheet. This contradicts the sufficiency direction of \cite[Proposition 1.4]{KX} and the capacity lower bound and positivity equivalence in \cite[Theorem 1.2]{LX} with their stated classes of joint measures. Equation (5) uses the regularized energy. The classical thermal capacity of \cite{Watson} uses a bound on a potential in the ambient space.

\paragraph{Dimension.}
With the same example the variational suprema in \cite[Theorem 1.3, (1.6)--(1.7)]{KX} and \cite[Definition 1.1 and Theorem 1.3]{LX} are infinite, whereas the random intersection has dimension zero almost surely. Proposition~\ref{prop:raw} also determines the literal suprema in P1--P2 of \cite{KX} on uncountable compact factors. The rectangle formula (17) gives the essential supremum of the random dimension. Equation (26) permits the zero-width integral after imposing (25).

The geometric assertions have independent proofs. Take compact parameter sets in positive time boxes. For Brownian motion in $d\ge2$ and the Brownian sheet in $d\ge2N$, Section~\ref{sec:contact.2} recovers the parabolic dimension formulas of \cite[Theorem 1.1]{KX} and \cite[Theorem 1.4]{LX}, with our convention for empty sets. For all $d$, parabolic dimension strictly below $d$ gives polarity by (10) and a cover. Strictly above $d$, a parabolic Frostman measure of exponent $s>d$ has bounded regularized energy since $p_{\epsilon^2+h}(z)\le C\max(\sqrt h,|z|)^{-d}$ for $h=|t-u|$ and $z=x-y$. This proves the strict dimension tests in \cite[Theorem 1.2]{LX}. See also \cite{TW} for Brownian motion.

\paragraph{Other transfers.}
After translating and rescaling time into $(0,1]$, Example~\ref{ex:cantor} also tests \cite[Corollary 3.13, p.~18, (3.51)--(3.52)]{EHdim}. The time set has Assouad dimension $1/12$ by uniform separation, hence satisfies the modified Assouad dimension hypothesis. Taking the full time set in (3.51) gives an infinite energy supremum and a zero geometric right-hand side, since the displayed covers in Example~\ref{ex:cantor} give parabolic dimension at most $1/2$. This concerns the integral identity separately from the random dimension theorem in \cite[Theorem 3.11]{EHdim}.

Tassopoulos and Sarkar \cite[Definition 5.2 and Corollaries 5.3 and 5.6]{TS} use $c=4$, $d=1$. Fix $t>0$ and initial data $h_0\in\mathcal I_t$ in their notation. By their Corollary 3.8 the KPZ profile at time $t$, restricted to any compact interval $[b,c']$ with $a<b<c'$, has the same null sets as rate-two Brownian motion started at $(a,0)$ and restricted to that interval. Indeed their two bounding product measures are $\eta\otimes\mathsf W$ and $\mathrm{Leb}\otimes\mathsf W$, with $\eta$ a probability and $\mathsf W$ the indicated Brownian law. Push them forward by $(y,w)\mapsto y+w$. In initial-value and increment coordinates at $b$, both pushforwards have the same Brownian increment factor. Their initial measures have densities $\eta*p_{2(b-a)}$ and $1$, respectively, by convolution. Both densities are strictly positive, so these pushforwards, including the $\sigma$-finite upper measure, are equivalent to the restricted Brownian law. This transfers the polar example, which has finite $J_\gamma$ for every $\gamma$ also at $c=4$. The regularized positivity test and rectangle dimension formula transfer by the same null-set equivalence.

\section{Expected capacities and a rectangle formula}\label{sec:contact}

Assume the hypotheses of Theorem~\ref{thm:graph} and take a Borel target $G\subset D\times[-M,M]^d$. Write $\Gamma=\{(t,X(t)):t\in D\}$. Take a bounded Borel label $g:G\to\mathbb R^k$, for instance the time, the value, or the value after an arbitrary bounded Borel drift. For $0<q<k$ put
\begin{equation*}
\mathcal C_{g,q}(G)^{-1}=
 \inf_{\mu\in\mathcal P(G)}\sup_{0<\epsilon\le1}
 \iint P_{\epsilon,1}(z,z')\big(1+|g(z)-g(z')|^{-q}\big)
                       \,\mu(dz)\mu(dz').
\end{equation*}
Here $P_{\epsilon,1}=p_{\epsilon^2+\Psi(t-s)}(x-y)$ for the continuous $\Psi$ of Section~\ref{sec:graph.2}.
\begin{theorem}[Expected capacity]\label{thm:expected}For the preceding data,
\begin{equation*}
\begin{aligned}
 \mathbb E\operatorname{Cap}_q\big(g(G\cap\Gamma)\big)&\asymp\mathcal C_{g,q}(G),\\
 \operatorname*{ess\,sup}\dim_H g(G\cap\Gamma)
    &=\sup\{0<q<k:\mathcal C_{g,q}(G)>0\}.
 \end{aligned}
 \tag{15}\label{eq:15}
\end{equation*}
\end{theorem}
Use zero for empty dimensions and empty suprema. The constants may depend on $q,k$ and the label box. The second line follows from the first by the Frostman energy theorem for analytic sets. Section~\ref{sec:contact.2} gives a covering formula for the spatial projection in all dimensions. The estimates in Section~\ref{sec:tails} quantify the probability of exceeding a given threshold.

\subsection{Transferring capacity through independent percolation}\label{sec:contact.1}

We use the percolation method of Peres \cite[Lemma 2.2 and Corollary 4.3]{Peres}. The detection of Hausdorff dimension by percolation goes back to Hawkes, as explained in \cite[Lemma 2.2]{PeresR}. Related averaging arguments for discrete walks appear in \cite{GKKR}. The point here is a transfer estimate for a family of positive forms on the original target, valid after projection by an arbitrary Borel map. In particular the comparison stays uniform when the first several levels of the tree are retained with probability one.

Enclose the label range inside one dyadic subdivision root (a translated cube of fixed side). Use consistent half-open children, and let $l(z,z')$ be the number of common steps of the label codes. For a bounded nonnegative positive semidefinite kernel $P$ replace $1+|g(z)-g(z')|^{-q}$ in the integral by $L=2^{ql(z,z')}$. The energies are comparable uniformly in $P$. One inequality follows from diameter. For the other expand the inverse power by dyadic scales. Nearby labels occupy equal or neighboring cubes and the mixed $P$-integral of two restrictions is at most half the sum of their self-integrals. Each cube has boundedly many neighbors. This proves the comparison by summation, including $P=1$. It also allows replacement of $\Psi$ by $\rho^2$ in (15), by sandwiching the heat kernels and applying the width comparison separately on each common-prefix cell.

Retain each edge of the label tree independently with probability $\theta=2^{-q}$. Let $G_n$ consist of those points whose first $n$ edges survive, $G_\infty=\bigcap_n G_n$. Use $P$ to denote a member of the family of kernels $P_{2^{-m},1}$, $m\ge0$. Put
\[
 E_P(\nu)=\sup_m\langle\nu,\nu\rangle_{P_{2^{-m},1}},\qquad
 E_{PL}(\nu)=\sup_m\langle\nu,\nu\rangle_{P_{2^{-m},1}L},
\]
with capacities $C_P,C_{PL}$. Thus $C_P$ is comparable to $\mathcal C$. To see that the weighted forms also increase with $m$, expand $L$ as the sum of $1$ and the common-prefix indicators of depth $i\ge1$ with coefficients $2^{qi}-2^{q(i-1)}$. Each indicator restricts both copies of the measure to the same cell.
\begin{lemma}[Transfer through the tree]\label{lem:transfer}
With absolute comparison constants,
\begin{equation*}
\mathbb E_{\rm tree} C_P(G_\infty)\asymp C_{PL}(G).
 \tag{16}\label{eq:16}
\end{equation*}
The same conclusion holds for the single kernel $P=1$. In both cases the lower comparison constant may be taken to be one.
\end{lemma}
\begin{proof}

For the lower bound take a probability $\mu$ of finite weighted energy. By regularity and Lusin's theorem restrict to a compact subset of mass arbitrarily close to one on which the \emph{code} is continuous, and renormalize. We may thus work on this compact set with $G_n$ relatively clopen. The measures $\nu_n=\theta^{-n}1_{G_n}\mu$ have expected mass one and expected $P$-energy at most the weighted energy, since the two-point multiplier has expectation $L_n=\theta^{-\min(l,n)}$. This holds for the supremum over $m$ by monotonicity of the forms. Cauchy--Schwarz applied to $\|\nu_n\|\le C_P(G_n)^{1/2} E_P(\nu_n)^{1/2}$ gives the lower bound at level $n$. Capacity is continuous down decreasing compact sets by weak compactness and lower semicontinuity of the supremum of continuous forms. Pass to the limit.

For the upper bound choose a random positive measure $\nu$ carried by $G_\infty$ with mass comparable to $C_P(G_\infty)$ and energy at most twice its mass, using zero for zero capacity. We justify measurability below. Work at an arbitrary finite depth $n$. Write $\mu=\mathbb E\nu$, $p=\|\mu\|$, and use subscripts $u$ for restriction to label leaf $u$. Fix a single $P$ in the defining family, using its bilinear form and seminorm. Let
\begin{equation*}
h_u=\theta^{-n}1_{\{u\text{ survives}\}},\qquad
 M=\sum_u h_u\mu_u,\qquad
 B=\mathbb E\|M\|_P^2=\iint P L_n\,d\mu\,d\mu .
\end{equation*}
Order leaves lexicographically, revealing all bits on their paths successively, with filtration $\mathcal H_u$ through leaf $u$. For $v\ge u$,
\begin{equation*}
\mathbb E[h_v\mid\mathcal H_u]
       =L_n(u,v)\quad\text{on survival of }u,
\end{equation*}
since the remaining edges of $v$ are unrevealed. Set $b_u=\mathbb E[\nu_u\mid\mathcal H_u]$. Nonnegativity, symmetry and support on survival give
\begin{equation*}
\begin{aligned}
 B/2&\le\mathbb E\langle\textstyle\sum_u b_u,M\rangle_P,\\
 \mathbb E\|\textstyle\sum_u b_u\|_P^2
 &\le 2\sum_{u\le v}\mathbb E\langle b_u,\nu_v\rangle_P
 \le 2\mathbb E\langle\textstyle\sum_u b_u,\nu\rangle_P .
\end{aligned}
\end{equation*}
For the first inequality retain the pairs $u\le v$ in the mixed form. Their terms are
\[
 \mathbb E\langle b_u,h_v\mu_v\rangle_P
   =L_n(u,v)\,\langle\mu_u,\mu_v\rangle_P,
\]
since $b_u$ is $\mathcal H_u$-measurable and vanishes on failure of $u$. For the second inequality expand the square and condition the later factor. Two applications of Cauchy--Schwarz yield $B\le16\mathbb E\|\nu\|_P^2\le32p$.

The same $\nu$ works at every depth since $\nu_u$ vanishes off survival to depth $n$. For the measurable choice use analytic selection. On the product of tree space and probability-measure space, carrying $G_\infty$ is a Borel condition by integration and each energy bound is Borel. Select at each dyadic reciprocal-energy threshold and scale a feasible probability by the largest feasible dyadic mass. The capacity is universally measurable by the same argument and uniformly bounded on the box. Now send $n\to\infty$, take the supremum over $P$, and normalize $\mu$ if $p>0$. This proves (16).\end{proof}

Apply (16) with $P=1$ on each deterministic label set $g(G\cap\Gamma)$ given the path. The left side is its probability of meeting the surviving tree, since constant-kernel capacity tests nonemptiness. For an analytic image one may work on its Borel preimage with the same code, lifting probabilities by measurable selection. Conditioning instead on the tree, the probability of the same event is comparable by (5) to $C_P(G_\infty)$ for the Gaussian kernels. A second application of (16) proves (15). All hit events are analytic projections, so the two ways of conditioning can be used under the completed product law. The corresponding capacities as functions of the path are universally measurable by the probability-measure selection argument on $G\cap\Gamma$.

\subsection{A rectangle formula for the spatial intersection}\label{sec:contact.2}

For compact $G$ let $R_q(G)$ be the infimum of
\begin{equation*}
\sum_\nu r_\nu^d u_\nu^q
\end{equation*}
over countable covers by products of a parameter box of side lengths $\ell_{i,j}$ and a spatial cube of side $u=2^{-k}$, where $r=2^{-j}$ and $0\le j\le k$. Use arbitrary translates. For Borel $G$ take the supremum of the contents of compact subsets. \begin{theorem}[Rectangle formula]\label{thm:rect}For $g(t,x)=x$,
\begin{equation*}
\operatorname*{ess\,sup}\dim_H\{X(t):(t,X(t))\in G\}
        =\sup\{q>0:R_q(G)>0\}.
 \tag{17}\label{eq:17}
\end{equation*}
\end{theorem}
In particular $G=E\times F$ gives a geometric formula for $X(E)\cap F$ without restrictions on the dimensions or regularity of the factors. The two radii allow the spatial cube to be much smaller than a typical increment on the time box. For one-parameter fBm the cost of $I\times Q$ is $|I|^{Hd}\operatorname{side}(Q)^q$ with $\operatorname{side}(Q)\le |I|^H$, up to dyadic rounding.

For the upper bound on compact $G$, a rectangle of these sizes is visited with probability at most $Cr^d$ by the small-cell estimate (10), using a bounded number of cells. Its contribution to expected $q$-dimensional spatial content is at most $Cr^du^q$. Thus $R_q=0$ implies zero $q$-dimensional Hausdorff content a.s. For Borel targets (15) localizes the dimension to a supremum over compact subsets by positive-measure restriction in the energy test.

Conversely suppose $R_q(G)>0$ for a compact $G$. Necessarily $q\le d$ by using $j=0$ and $k\to\infty$. For $0<p<q$ there is a probability $\mu$ on $G$ satisfying
\begin{equation*}
\mu(B\times Q)\le C r^d u^p
 \tag{18}\label{eq:18}
\end{equation*}
on every indicated rectangle. Use open translates with side lengths doubled for the fractional cover, of cost $r^d u^p$ per unit weight. For a finite weighted cover of $G$ giving each point total weight at least one, replace each rectangle by boundedly many cells of the same shape on a fixed grid for its scale pair, each with its original weight. At each point some pair $(j,k)$ contributes at least $c2^{-k(q-p)}$, since $\sum_{k\ge0}(k+1)2^{-k(q-p)}<\infty$. Take all grid cells reaching this threshold. They cover $G$ with total $q$-cost bounded by a constant times the weighted $p$-cost. Thus the fractional infimum for $1$ is positive. The infimum for covering a continuous function on $G$ from above by nonnegative weighted indicators is sublinear. Hahn--Banach extends its value on $1$ to a dominated linear functional, positive since nonpositive functions cost zero. Riesz representation and approximation from below on the open rectangles give (18) after normalization. Fixed enlargements cost only bounded factors.

For $0<s<p$ this measure has finite energy in (15) with $q$ there replaced by $s$. At fixed $z=(t,x)$ group the second points by $\rho(t-t')\asymp r\ge\epsilon$, putting all smaller lags into the last band $r=\epsilon$ for dyadic $\epsilon$. For $|x-x'|\asymp u\le r$ the cost is at most $Cr^{-d}u^{-s}r^du^p$ by (18). The spatial diagonal has zero measure by (18). For distances in $[lr,(l+1)r]$, $l\ge1$, cover by $C(l+1)^d$ spatial cubes of side $r$ and use the extra Gaussian factor $e^{-cl^2}$. The total per band is $O(r^{p-s})$, summable uniformly. Coarser lags use $j=0$ and boundedly many time boxes. Equation (15) gives the lower bound on letting $s,p\uparrow q$.

For powers and $d\ge Q=\sum_i1/H_i$, (17) reduces to
\begin{equation*}
\left(\dim_H(G;\rho_{\rm par})-d\right)_+,\qquad
 \rho_{\rm par}((t,x),(s,y))=\max\left\{\max_i|t_i-s_i|^{H_i},|x-y|\right\},
\end{equation*}
since the power metric gives equivalent boxes. Indeed each rectangle splits into $O((r/u)^Q)$ parabolic boxes of side $u$, with total $(d+q)$-cost at most $Cr^du^q$. Conversely the rectangles with $u=r$ are parabolic boxes. For $d<Q$ the rectangle costs retain information lost by using equal scales alone.

\subsection{Equal factor and product dimensions, different intersections}\label{sec:contact.3}

Consider the geometric data in the question after Corollary 1.5 of \cite{LX}. Proposition~\ref{prop:raw} determines the supremum defined there by the integral without regularization. For the essential supremum of the random intersection dimension we now give two examples for real Brownian motion. Both have
\begin{equation*}
\dim_H E=\dim_H F=1/4,\qquad
 \dim_H(E\times F;\rho_{\rm par})=5/4,
\end{equation*}
where $\rho_{\rm par}=\max(|t-s|^{1/2},|x-y|)$. The essential suprema of the intersection dimensions are \emph{$1/12$ and $3/20$}.

Use binary sets in $[1,2]$ and $[0,1]$ with prescribed digits either free or fixed to zero, translating the first by one. Let $A_j$ count free time digits among the first $2j$, and $B_k$ free space digits among the first $k$. Put $D_k=\max_{0\le j\le k}(j-A_j)$. Then the right side of (17) equals
\begin{equation*}
\left(\liminf_k (B_k-D_k)/k\right)_+ .
\end{equation*}
Indeed at shape $(j,k)$ the natural cover has $2^{A_j+B_k}$ cells, and fair independent free digits give any translate mass at most $4\cdot 2^{-A_j-B_k}$ (use closed cylinders when coding endpoints). Minimize the cost exponent $A_j+B_k-j-qk$ over $j\le k$ for the upper bound, and use that mass estimate at all shapes for the lower bound. The same argument gives the three displayed dimensions as the liminfs of $A_k/(2k),B_k/k,(A_k+B_k)/k$.

Start with $n=8$, $A_n=n/2,B_n=3n/4,D_n=n/2$, freeing the first four time digits and first six space digits. Choose $f=1$ or $3$, fixed throughout. Set $m=fn$, $M=2m+n$ and use these numbers of free digits per step, with $1/4$ meaning one free digit every four steps.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Steps & Time & Space\\
\midrule
$(n,m]$ & 1 & $1/4$\\
$(m,m+2n]$ & 2 & 0\\
$(m+2n,M]$ & 2 & $1/4$\\
$(M,3M]$ & 0 & 1\\
\bottomrule
\end{tabular}
\end{center}

At $M$ the counts are $(3M/2,M/4)$ and at $3M$ the initial ratios recur, including $D_{3M}=3M/2$. Repeat with $n\gets3M$. Linear interpolation within blocks costs at most one digit. The minima of $A_k/k,B_k/k,(A_k+B_k)/k$ in each cycle are $1/2,1/4,5/4$ up to $O(1/n)$. Until $M$ the deficit $D_k=n/2$ stays constant. The ratio $(B_k-D_k)/k$ starts at $1/4$, reaches its minimum at $m+2n$ and then increases up to $M$, ignoring rounding. After $M$ it first increases with constant deficit, then equals $3M/(4k)$ when $D_k=k-3M/2$. Thus its limiting minimum is
\begin{equation*}
\frac{m}{4(m+2n)}=\frac{f}{4(f+2)} .
\end{equation*}
This proves the separation.

\section{Strict Hausdorff dimension tails}\label{sec:tails}

\subsection{A restriction on the admissible measures}\label{sec:tails.1}

Keep the hypotheses of Theorem~\ref{thm:graph}. Let $G\subset D\times[-M,M]^d$ be Borel and $g:G\to\mathbb R^k$ bounded Borel. Write $\Gamma=\{(t,X(t)):t\in D\}$ and $S=g(G\cap\Gamma)$. Use the regularized kernel $P_\epsilon=P_{\epsilon,1}$ of the graph theorem. For finite positive measures put
\begin{equation*}
\mathcal E(\mu)=\sup_{0<\epsilon\le1}\iint P_\epsilon\,d\mu\,d\mu,\qquad
 W_s(\mu)=\sup_{0<\epsilon\le1}\iint P_\epsilon(z,z')
       \big(1+|g(z)-g(z')|^{-s}\big)\,\mu(dz)\mu(dz').
\end{equation*}
For $0\le\gamma<k$ set
\begin{equation*}
\mathcal A_\gamma=\{\mu\in\mathcal P(G): W_s(\mu)<\infty
                   \text{ for some }\gamma<s<k\},\qquad
 D_\gamma(G,g)=\left[\inf_{\mathcal A_\gamma}\mathcal E(\mu)\right]^{-1}.
 \tag{19}\label{eq:19}
\end{equation*}
The empty infimum gives capacity zero. Only the \emph{unweighted} energy enters the infimum. The weighted energy determines eligibility and can be arbitrarily large. For $G=E\times F$ and $g(t,x)=x$, $S=X(E)\cap F$. For one-parameter fBm the kernel can be taken to be $p_{\epsilon^2+|t-u|^{2H}}(x-y)$ throughout, with $p_v$ the normal density of covariance $vI_d$.

\begin{theorem}[Strict dimension tails]\label{thm:tails}
Uniformly in $G,g,\gamma$,
\begin{equation*}
c D_\gamma(G,g)\le\mathbb P\{\dim_H S>\gamma\}
                           \le C D_\gamma(G,g).
 \tag{20}\label{eq:20}
\end{equation*}
The constants are those of the bounded-box graph estimates up to fixed field-dependent factors. They stay bounded as the witnessing exponent approaches $\gamma$. Use dimension zero for the empty set. For fixed $0<s<k$, imposing $W_s<\infty$ in (19) instead gives the same comparison for $\mathbb P\{\operatorname{Cap}_s(S)>0\}$.
\end{theorem}

\subsubsection*{Proof by delaying the first percolation step}

The repeated independent tests in \cite{He} detect a strict inequality by a union of probes. Here we delay branching randomness in a single tree. This will separate the finiteness condition from the energy being minimized.
Use the label tree of the transfer estimate (16). Retain the first $n$ levels with certainty and the later edges independently with probability $2^{-s}$. The common-prefix factor for two labels with $l$ shared steps becomes
\begin{equation*}
L_{n,s}=2^{s(l-n)_+}.
\end{equation*}
In (16) replace the normalized survival multiplier at depth $m$ by $2^{s(m-n)_+}1_{\{\text{survival}\}}$. Both its two-point expectation and its conditional expectation along an earlier surviving path use $2^{s(\min(m,l)-n)_+}$. The proof, including the absolute constants, is unchanged.

Let $H_n$ be the event that some label of a contact survives. Given a path, its probability tends to $1_{\{\operatorname{Cap}_s(S)>0\}}$. For zero capacity this follows from (16) with kernel one, since $L_{n,s}\ge 2^{-sn}2^{sl}$. For positive capacity take a probability on $S$ of finite $2^{sl}$-energy. Its $L_{n,s}$-energy tends to one by domination. The lower bound from the second moment in (16) has constant one, so the conditional probability tends to one. Analytic images allow lifting by measurable selection.

Given the tree, apply the graph theorem to the surviving part of $G$. Averaging and using (16) gives
\begin{equation*}
\mathbb P(H_n)\asymp
 \left[\inf_{\mu\in\mathcal P(G)}\sup_\epsilon
       \iint P_\epsilon L_{n,s}\,d\mu\,d\mu\right]^{-1}.
\end{equation*}
For every finite $n$, finiteness here is equivalent to $W_s(\mu)<\infty$ by the common-prefix comparison. For such $\mu$ the supremum is between $\mathcal E(\mu)$ and $\mathcal E(\mu)+2^{-sn}\sup_\epsilon\iint P_\epsilon 2^{sl}\,d\mu\,d\mu$. Testing on any fixed eligible probability bounds the upper limit and gives convergence of the infima to $\inf_{W_s<\infty}\mathcal E$. Constants in the dyadic comparison were only used for finiteness. This gives the fixed-$s$ assertion with uniform constants. Let $s\downarrow\gamma$ and use the Frostman energy criterion on the analytic set $S$ to obtain (20). The same dyadic argument and the width comparison in the graph proof permit equivalent power kernels in (19).\qed

\subsection{Compact reduction and the lower bound by contact measures}\label{sec:tails.2}

We record two details for a direct treatment of Brownian motion. The event $\dim_H S>\gamma$ can be exhausted in probability by restricting to deterministic compact $K\subset G$ on which $g$ is continuous. Indeed, for rational $\gamma<s<k$, on the event of positive $s$-capacity choose a probability carried by $G\cap\Gamma$ with finite $s$-energy after projection. Existence follows by lifting a finite-energy measure on $S$. Universal measurability follows by selection on path space times the Polish space of probabilities, since integration makes both the support condition and the energy test Borel. Extend by zero and use inner regularity and Lusin's theorem for its mean measure. If the discarded mean mass is below $\delta$, the selected probability gives the retained compact set positive mass except on a set of probability at most $\delta$ within the event. Let $s\downarrow\gamma$. On the deterministic side, restricting any eligible measure to such compacts of mass tending to one preserves eligibility, and normalization costs only the inverse squared mass.

Fix $\gamma<s<k$ and a probability $\mu$ carried by such a $K$ with $W_s(\mu)<\infty$. Consider the random measures
\begin{equation*}
\nu_\epsilon(dt\,dx)=w(t,x)p_{\epsilon^2}(X(t)-x)\,\mu(dt\,dx)
\end{equation*}
for a positive continuous bounded weight $w$ on $K$. The expected $s$-energy of $g_*\nu_\epsilon$ is uniformly bounded. Indeed apply the two-point density bound in (9) with the extra label factor, then compare widths on each common-prefix cell as in (15). Write $m_\epsilon=\|\nu_\epsilon\|$. Along any sequence $\epsilon\downarrow0$ with $\mathbb E m_\epsilon\to a>0$ and $\limsup\mathbb E m_\epsilon^2\le b<\infty$,
\begin{equation*}
\mathbb P\{\dim_H S>\gamma\}\ge a^2/b .
 \tag{21}\label{eq:21}
\end{equation*}
For $0<\delta<a$ the probability of mass at least $\delta$ is asymptotically at least $(a-\delta)^2/b$. Requiring also mass and projected energy at most $R$ costs $O(1/R)$ by Markov's inequality. On the limsup take a weakly converging subsequence on $K$. Uniform decay of the Gaussian density away from the realized graph puts the limit on $\Gamma$. Its mass is at least $\delta$, and its projected energy is at most $R$ by lower semicontinuity. Now send $R\to\infty$ and $\delta\downarrow0$. This argument uses no uniform bound on $W_s$ across candidates.

\subsection{Brownian motion and the Martin kernel}\label{sec:tails.3}

He \cite[Theorem 1, p.~2 and discussion on p.~7]{He} obtains a factor-two comparison for compact products $E\times F$ using an average of Martin capacities. That argument takes finite time layers, then neighborhoods of the spatial target, and finally a limit over random probes. We give a direct capacity on the original target using the class in (19). The lower estimate uses second moments as in \cite{BPP}. For the upper estimate the first hit need not witness a large dimension. We construct an adapted increasing process which assigns little mass to every small label ball.

Take standard Brownian motion from zero on $[a,b]$, $0<a<b<\infty$. In (19) take $\Psi(t-u)=|t-u|$. Write $z=(t,x)$ and $z'=(u,y)$. For $t<u$ put
\begin{equation*}
M_\epsilon(z,z')=\frac{p_{u-t+\epsilon^2}(y-x)}{p_{u+\epsilon^2}(y)} .
\end{equation*}
Extend by symmetry, averaging the two expressions at equal times. This ratio uses the transition density from the earlier point and the density from the origin, both smoothed at the destination. Its off-diagonal limit is the space-time Martin kernel in the normalization of Benjamini, Pemantle and Peres~\cite{BPP}, symmetrized by using the earlier point first. Define
\begin{equation*}
\mathcal M(\mu)=\lim_{\epsilon\downarrow0}\iint M_\epsilon\,d\mu\,d\mu,
 \qquad \mathfrak M_\gamma=\left[\inf_{\mu\in\mathcal A_\gamma}\mathcal M(\mu)\right]^{-1}.
\end{equation*}
\begin{theorem}[Martin capacity]\label{thm:martin}For $0\le\gamma<k$,
\begin{equation*}
\boxed{\ \mathfrak M_\gamma\ \le\
             \mathbb P\{\dim_H S>\gamma\}\ \le\ 2\mathfrak M_\gamma\ } .
 \tag{22}\label{eq:22}
\end{equation*}
\end{theorem}
In the convention with zero kernel backwards and half weight on ties, the capacity doubles and the comparison factors become $1/2$ and $1$. Section~\ref{sec:tails.5} proves optimality of both constants in (22), uniformly over boxes and thresholds. By countable exhaustion the estimate extends to Borel targets at all positive times, taking the supremum of capacities over bounded boxes away from zero with bounded labels.

\paragraph{Existence of the energy limit.} On a fixed box the denominators are bounded above and below by positive constants. For eligible measures replace the reciprocal denominator by $b(z)b(z')$, $b(t,x)=p_t(x)^{-1/2}$. The resulting integral increases to a finite limit by spatial Fourier inversion, since $e^{-|\xi|^2|t-u|/2}$ is positive definite in time and $\mathcal E(b\mu)<\infty$. The difference has a limit by splitting at $|t-u|+|x-y|=\delta$. Near the diagonal the coefficient difference is $O(\delta+\epsilon^2)$ times a bounded-energy kernel, and off it the kernels converge boundedly.

\paragraph{Lower bound.} In (21) use $w(t,x)=1/p_t(x)$, so $\mathbb E m_\epsilon\to1$. For $t\le u$, integrate the two densities first over $B_u$ given $B_t=v$. The normalized integrand for the second moment is
\begin{equation*}
\int p_{\epsilon^2}(v-x)\frac{p_t(v)}{p_t(x)}
            \frac{p_{u-t+\epsilon^2}(y-v)}{p_u(y)}\,dv.
\end{equation*}
On $|v-x|\le\sqrt{\epsilon}$ the first ratio is $1+o(1)$ uniformly. The complementary contribution is $o(1)$ uniformly by the Gaussian tail times $O(\epsilon^{-d})$. Convolution and $p_{u+2\epsilon^2}(y)/p_u(y)=1+o(1)$ thus give an upper bound $(1+o(1))M_{\sqrt2\epsilon}(z,z')+o(1)$, with the averaged version at ties by symmetry. Equation (21) and compact restriction give the first inequality of (22).

\paragraph{An increasing process carried by contacts.} For the upper bound fix compact $K$ with $g$ continuous, and $\gamma<q<k$. Use the compact space of infinite dyadic addresses of a closed cube containing the labels. Let $\pi$ map addresses continuously to points, retaining all addresses on boundaries. For a compact label set $U$ define $h(U)$ by the infimum of the cost of finite cylinder covers of $\pi^{-1}U$, charging $2^{-qn}$ for a cylinder of depth $n$. Compactness gives continuity on decreasing compact sets. The function $h$ is monotone and satisfies the submodular inequality
\begin{equation*}
h(U\cup V)+h(U\cap V)\le h(U)+h(V).
\end{equation*}
Indeed take two antichain covers. Keep the maximal cylinders for the union, assigning the remaining nested cylinders to the intersection, splitting duplicates one to each. A ball of radius $r$ has content at most $Cr^q$ by counting intersecting level cubes. If $\dim_H U>q$ then $h(U)>0$ by projecting covers.

Let $S_t$ be the labels of contacts in $K$ up to time $t$ and set $A_t=\min(1,h(S_t)/\delta)$, $\delta>0$. The process is adapted because containment of the compact address set in any fixed finite cylinder cover is measurable by compact projection of the complementary contact condition, and the list of covers is countable. It is right continuous by decreasing compactness and left continuous since the new labels in a shrinking interval have diameter tending to zero by path continuity and uniform continuity on $K$. It starts at zero, since a single time contributes at most one label. The measure $dA_t$ is carried by the closed set of contact times. Moreover, pathwise for each label ball $U$ of radius $r$,
\begin{equation*}
\int 1_{\{g(t,B_t)\in U\}}\,dA_t\le C r^q/\delta .
 \tag{23}\label{eq:23}
\end{equation*}
To see this, cover the compact contact times with labels in the closed ball by a finite union of intervals where all contact labels lie in the doubled ball. For disjoint component intervals in time order, let $V_j$ consist of labels added in the $j$th closed interval. Its initial history contains $\bigcup_{i<j}V_i$. Submodularity bounds the gain of $h$ by $h(\bigcup_{i\le j}V_i)-h(\bigcup_{i<j}V_i)$. Sum and use the ball bound. Endpoints carry no mass.

\paragraph{Upper bound.} Let $\mu$ be the expectation of $(t,B_t)_*dA_t$ and $p=\mathbb E A_b$. For any nonnegative Borel $f$ and fixed $(u,y)$,
\begin{equation*}
\int_{t\le u} f(t,x)p_{u-t+\epsilon^2}(y-x)\,\mu(dt\,dx)
 =\mathbb E\left[p_{\epsilon^2}(y-B_u)
             \int_{[a,u]} f(t,B_t)\,dA_t\right] .
 \tag{24}\label{eq:24}
\end{equation*}
Indeed integrate over levels $v\in(0,1)$ of the continuous increasing process. The first time $A_t\ge v$ is a stopping time with value infinity if absent. The strong Markov property on reaching it by $u$ gives (24).

For $f=1$, dividing by $p_{u+\epsilon^2}(y)$ bounds the forward integral by one. Since the time marginal is diffuse, symmetrizing gives $\iint M_\epsilon\,d\mu\,d\mu\le2p$. Taking $f$ to restrict the label to a ball about $g(u,y)$ bounds that forward integral by $Cr^q/\delta$ by (23). Summing dyadic annuli gives $W_s(\mu)<\infty$ for every $\gamma<s<q$. If $p>0$ then $\mu/p$ is eligible and $\mathcal M(\mu/p)\le2/p$. Thus $p\le2\mathfrak M_\gamma$. Letting $\delta\downarrow0$ bounds the probability of dimension greater than $q$ on $K$. Send $q\downarrow\gamma$ and use Section~\ref{sec:tails.2}.\qed

The choice of objective in (19) matters. For $S=B([1,2])\cap[0,\delta]$ in dimension one, $B_1<0,B_2>1$ forces $\dim_H S=1$ with fixed positive probability, while $\operatorname{Cap}_s(S)\le\delta^s$ for each $s>0$. Minimizing a fixed weighted energy would lose this uniform lower bound.

\subsection{A geometric test for the spatial intersection}\label{sec:tails.4}

For $g(t,x)=x$, the infimum in both (20) and (22) can be computed from the unsmoothed kernel on a geometrically restricted class. Let $\mathcal R_\gamma$ consist of probabilities carried by $G$ such that for \emph{some} $q>\gamma$ and $C_\mu<\infty$,
\begin{equation*}
\mu(B\times Q)\le C_\mu r^d v^q,\qquad
 r=2^{-j},\quad v=2^{-l},\quad 0\le j\le l ,
 \tag{25}\label{eq:25}
\end{equation*}
for every parameter box $B$ of side lengths $\ell_{i,j}$ and spatial cube $Q$ of side $v$. The constant $C_\mu$ is unrestricted. For one-parameter fBm this amounts to the bound $C_\mu |I|^{Hd}v^q$ for intervals $I$ and $0<v\le |I|^H\le1$, up to dyadic rounding. Then
\begin{equation*}
\begin{aligned}
 \mathbb P\{\dim_H(X(E)\cap F)>\gamma\}
 &\asymp
 \left[\inf_{\mu\in\mathcal R_\gamma(E\times F)}
     \iint_{t\ne u} p_{\Psi(t-u)}(y-x)\,\mu(dt\,dx)\mu(du\,dy)\right]^{-1},\\
 \mathfrak M_\gamma(E\times F)^{-1}
 &=\inf_{\mu\in\mathcal R_\gamma(E\times F)}
       2\iint_{t<u}\frac{p_{u-t}(y-x)}{p_u(y)}\,\mu(dt\,dx)\mu(du\,dy)
       .
 \end{aligned}
 \tag{26}\label{eq:26}
\end{equation*}
The second formula is for Brownian motion. In that formula $\mathcal R_\gamma$ uses $H=1/2$. The first formula also allows $\Psi(t-u)=|t-u|^{2H}$ for the isotropic fractional Brownian field. The second exhibits the ordinary forward space-time Martin kernel with an admissible class tailored to the threshold. Both formulas hold for general $G$ with the corresponding spatial contact set.

Indeed (25) implies $W_s<\infty$ for $\gamma<s<q$ by the annular sum following (18). Conversely if $W_s<\infty$, choose $\gamma<q<s$. For each $(j,l)$, center the rectangle with doubled sides at $z$, writing it as $R_{j,l}(z)$. Since on this rectangle $P_r(z,z')\ge c r^{-d}$ and $|x-y|\le C v$,
\begin{equation*}
\int\mu(R_{j,l}(z))\,\mu(dz)\le C W_s(\mu) r^d v^s.
\end{equation*}
The sum of these bounds divided by $r^d v^q$ converges, by $\sum_{l\ge0}(l+1)2^{-l(s-q)}<\infty$. Restrict to sets of mass tending to one where all the ratios $\mu(R_{j,l}(z))/(r^d v^q)$ are uniformly bounded. A retained point in any given rectangle supplies the centered cover for (25). After normalization the energy cost increases by at most the inverse squared retained mass. Thus either infimum can be taken over $\mathcal R_\gamma$.

To see that every such measure has diffuse time marginal, cover the bounded label box by $O(r^{-d})$ cubes of side $r$ in (25). Furthermore the contribution of $|x-y|\le\delta$ to any smoothed energy in (26) is $O_\mu(\delta^s)$ by $W_s<\infty$ and the lower bound for the Brownian denominator on the box. Away from this strip convergence is bounded. For $\Psi$ of the graph theorem, the supremum over widths is the limit by (8). For $|t-u|^{2H}$ the same holds by positive definiteness of $\exp(-c|t-u|^{2H})=\mathbb E e^{i\sqrt{2c}(B_t^H-B_u^H)}$, where $B^H$ here is a scalar $N$-parameter fractional Brownian field. Dyadic rounding and covering a box by boundedly many comparable boxes give the continuous side length convention of Theorem~B. This proves (26) and Theorem~B apart from optimality. The example in Section~\ref{sec:diagonal} explains the importance of imposing (25) before using the raw integral.

\subsection{Both Martin constants are optimal}\label{sec:tails.5}

Fix any $0\le\gamma<2$. We exhibit both limits of the ratio of probability to capacity in (22) using planar Brownian motion, $g(t,x)=x$, and products of closed intervals and closed disks in a single bounded box. Almost surely the image of every nontrivial time interval has dimension two. Indeed for each rational interval the image of Lebesgue measure has finite expected $s$-energy for $0<s<2$ by integrating $C_s|t-u|^{-s/2}$. Use countably many exponents and intervals.

\paragraph{Ratio tending to one.} Fix a disk $F$ of positive radius, let $E=[1,1+T]$ and $p=\int_F p_1(x)\,dx$. As $T\downarrow0$ the probability tends to $p$ by continuity and the null boundary. Test (26) with uniform time on $E$ and spatial density $1_F p_1/p$. This product satisfies (25) for $q<2$, since its mass on a rectangle is at most $C_T r^2 v^2$. For $t<u$ the later spatial density divided by $p_u(y)$ is at most $(1+o(1))/p$ uniformly as $T\downarrow0$. Integrating the transition density first in $y$ bounds the energy by $(1+o(1))/p$. Thus $\mathfrak M_\gamma\ge(1-o(1))p$, giving the limit by (22).

\paragraph{Ratio tending to two.} Take $F=\overline B(0,r)$, $L=\log(1/r)$, $T=1/L$ and $E=[1,1+T]$. Write $U_r=1_F/(\pi r^2)$. The expected occupation $\mathbb E\int_E U_r(B_t)\,dt$ is $(1+o(1))T/(2\pi)$. From any stopping time in $E$ the conditional expected remaining occupation is at most
\begin{equation*}
\int_0^T \min\left(\frac1{\pi r^2},\frac1{2\pi h}\right)dh
                          =(1+o(1))L/\pi .
\end{equation*}
Apply the bound to the first entrance in the open disk after time one, a stopping time for the usual right-continuous filtration even though the entry value may be on its boundary. The boundary has zero expected occupation time. Dividing the mean occupation by this upper bound gives probability at least $(1-o(1))T/(2L)$ of a visit to the open disk. Each such visit supplies a nontrivial interval inside $F$ by continuity. Thus the dimension tail is at least $(1-o(1))T/(2L)$.

For a matching upper estimate on the capacity, write $J$ for the Brownian form before division by the marginal density, with kernel $p_{|u-t|+\epsilon^2}(y-x)$ in the limit $\epsilon\downarrow0$. Test against $\pi_r$, uniform time on $[1-T^2,1+T+T^2]$ of length $T'=T+2T^2$, times spatial density $U_r$. Its self-energy is bounded by
\begin{equation*}
J(\pi_r)\le \frac2{T'}\int_0^{T'}\min\left(\frac1{\pi r^2},\frac1{2\pi h}\right)dh
                    =(1+o(1))\frac{2L}{\pi T}.
\end{equation*}
At every point of $E\times F$ the potential of $\pi_r$ from the two lag intervals $r^2 L\le |t-u|\le T^2$ alone is at least
\begin{equation*}
\frac2{T'}\int_{r^2 L}^{T^2}\frac{e^{-2/L}}{2\pi h}\,dh
                    =(1-o(1))\frac{2L}{\pi T}.
\end{equation*}
These bounds follow for the limiting self and mixed forms by domination for the former and restriction to the separated lags for the latter. Apply Cauchy--Schwarz at positive width and take the limit. Every eligible probability $\mu$ on $E\times F$ has $J(\mu)\ge(1-o(1))2L/(\pi T)$. The reciprocal marginal at the later point is at least $2\pi$, hence $\mathcal M(\mu)\ge(1-o(1))4L/T$. Consequently $\mathfrak M_\gamma\le(1+o(1))T/(4L)$, proving the second limit by (22).

\section{Packing dimension and inverse images}\label{sec:packing}

Under the hypotheses of Theorem~\ref{thm:graph} take $G\subset D\times[-M,M]^d$ Borel, $\Gamma$ the random graph, $g:G\to\mathbb R^k$ bounded Borel, $S=g(G\cap\Gamma)$. The choice $G=E\times F$, $g(t,x)=t$ gives $S=E\cap X^{-1}(F)$, including Question 7.5 of \cite{Xsurvey} for fields satisfying the hypotheses. Use dimension zero for the empty set. See also the exact joint law in Appendix~\ref{sec:conditional}.

\subsection{A capacity for packing dimension tails}\label{sec:packing.1}

In a Hausdorff test one controls all sufficiently fine scales. For packing dimension it suffices that typical points see small masses infinitely often. The issue is that the favorable scales of a random contact measure can depend on the path. We transfer them first to restrictions of its deterministic mean, and recover full local masses only after the contact measure has been constructed in the reverse direction. Compare the projection problems for Gaussian images in \cite{Xpack,Balka}.

Write $\mathcal E$ for the supremum of the forms with kernel $P_{\epsilon,1}$ in the graph theorem. Use ordinary half-open dyadic cubes of side $2^{-n}$ in label space. For $0\le\gamma<k$, call a probability $\mu$ carried by $G$ admissible if $\mathcal E(\mu)<\infty$ and there are $s>\gamma$ and Borel $G_n\subset G$ with
\begin{equation*}
\mu(\limsup_n G_n)=1,\qquad
 \sum_{Q\text{ of level }n}
     \mathcal E\big(\mu|_{G_n\cap g^{-1}Q}\big)\le C_\mu 2^{-ns}
                   \quad(n\ge1).
 \tag{27}\label{eq:27}
\end{equation*}
Define $\mathcal D^P_\gamma(G,g)$ as the reciprocal infimum of $\mathcal E(\mu)$ over these probabilities. No bound on $C_\mu$ is imposed. \begin{theorem}[Packing tails]\label{thm:packing}We have
\begin{equation*}
\mathbb P\{\dim_P S>\gamma\}\asymp\mathcal D^P_\gamma(G,g).
 \tag{28}\label{eq:28}
\end{equation*}
Constants are independent of the threshold. The favorable subsequence in (27) may depend on the point. For positive hit probability the conditional tail is comparable to $\mathcal D^P_\gamma(G,g)/\mathcal C(G)$ by (5). Taking $g(t,x)=x$ instead gives the packing tails for $X(E)\cap F$.
\end{theorem}

\subsubsection*{The measure criterion used below}

An analytic subset of bounded Euclidean space has packing dimension greater than $\gamma$ iff for some $s>\gamma$ it carries a probability $\lambda$ such that $\lambda(Q_n(y))\le 2^{-ns}$ infinitely often for $\lambda$-almost every $y$. A fixed constant factor or a small decrease of the exponent is harmless. The same criterion works with arbitrary addresses on the closed dyadic tree if one uses the probability of the address cylinder.

Here are details using the countably stabilized upper box dimension definition of $\dim_P$. A set of upper box dimension below $s$ meets $O(2^{ns'})$ level-$n$ cubes for some $s'<s$, including all boundary choices. The total mass there in cylinders of mass at most $2^{-ns}$ is summable, which proves the sufficient direction. Conversely let $s<\dim_P S$ and represent $S$ as the continuous image of a Polish space. Remove the union of all basic open sets whose images have packing dimension at most $s$. The remaining nonempty closed subspace has image of packing dimension greater than $s$ in every nonempty relatively open piece, by countable stability. Recursively in each such piece choose a level $n$ larger than the parent's and at least $2^{ns}$ image points mutually separated by more than $4\sqrt k\,2^{-n}$. Such levels exist by upper box dimension. Take small relatively open neighborhoods of their preimages with closures inside the piece, diameters tending to zero in a complete metric, retaining separation greater than $2\sqrt k\,2^{-n}$. Split mass equally among these children. Completeness gives limit points and each branch encounters the required small cube masses at every split. This proves the criterion. For analytic contact images lift probabilities to contacts by universally measurable selection. For a Borel relation in path and contact, the tests on probabilities are Borel by integration, so the existence events are analytic and the witnesses can be selected universally measurably.

\subsubsection*{Upper bound in (28)}

Fix $s>\gamma$ and consider the event with a witness of the measure criterion at exponent $s$. On this event choose a random probability $\nu$ on $G\cap\Gamma$ projecting to such a witness, zero otherwise. Its mean $\mu$ has mass $p$ equal to the event probability, and $\mathcal E(\mu)\le Cp$ by (6). For each $n$ retain only contacts in label cubes $Q$ with $\nu(g^{-1}Q)\le 2^{-ns}$, obtaining $\nu_n$. Write $\mu_n=\mathbb E\nu_n=f_n\mu$. By (6) applied to $2^{ns}\nu_n|_{g^{-1}Q}$,
\begin{equation*}
\sum_Q\mathcal E(\mu_n|_{g^{-1}Q})\le C2^{-ns}p.
\end{equation*}
For $0<2\delta<s-\gamma$ put $G_n=\{f_n\ge2^{-n\delta}\}$ using Borel versions on $G$. The expected mass removed at this step $\mathbb E\nu_n(G\setminus G_n)$ is at most $2^{-n\delta}p$. Summability and the witness property imply $\mu(\limsup G_n)=p$. On $G_n$, $\mu\le 2^{n\delta}\mu_n$ in restriction, so (27) holds after normalization with exponent $s-2\delta$. This bounds $p$ by $C\mathcal D^P_\gamma$. Let rational $s$ decrease to $\gamma$.

\subsubsection*{Lower bound in (28)}

Restrict an admissible $\mu$ to a compact $K\subset\limsup G_n$ of mass arbitrarily close to one and renormalize. By Lusin's theorem arrange continuity on $K$ of $g$, its address map and the map to the sequence $(1_{G_n})_n$. Thus each finite-level restriction is clopen there. Write again $\mu$ for this probability. Use the random measure
\begin{equation*}
\eta_\epsilon(dt\,dx)=p_{\epsilon^2}(X(t)-x)\,\mu(dt\,dx).
\end{equation*}
By (9) its expected mass is bounded below, its second moment is at most $C\mathcal E(\mu)$, and, for $\gamma<q<s$,
\begin{equation*}
\mathbb E\sum_n 2^{nq}\sum_Q
     \eta_\epsilon(G_n\cap g^{-1}Q)^2\le C C_\mu \sum_n 2^{-n(s-q)}.
\end{equation*}
By the second moment inequality the mass exceeds a fixed positive constant with probability at least $c/\mathcal E(\mu)$. Requiring the mass and displayed sum also bounded by a large $R$ costs $o_R(1)$ uniformly in $\epsilon$. Take a limsup along $\epsilon\downarrow0$ and a pathwise weak subsequence on $K$. The limit $\eta$ is nonzero, carried by the contacts, and satisfies the same sum bound by clopenness and Fatou.

For $\eta$-almost every $z$,
$\eta(G_n\cap g^{-1}Q_n(g(z)))\le2^{-nq}$ for all but finitely many $n$ for which $z\in G_n$. Indeed the exceptional $\eta$-mass is at most $2^{nq}$ times the sum of squares at level $n$, and we apply Borel--Cantelli. On the other hand, the mass of points in $G_n$ where this restricted cube mass is below $2^{-n\delta}\eta(g^{-1}Q_n(g(z)))$ is at most $2^{-n\delta}\|\eta\|$. Hence infinitely often the \emph{full} cube mass is at most $2^{-n(q-\delta)}$ for $\eta$-almost every point. Choose $q-\delta>\gamma$. The criterion gives $\dim_P S>\gamma$. Send $R\to\infty$, exhaust the original mass and optimize.\qed

\subsection{Inverse images on a full box}\label{sec:packing.2}

Take $G=D\times F$ with $D$ a nondegenerate parameter box, and $g(t,x)=t$. Here is a test using \emph{only measures on $F$}. With the scales of the graph theorem let
\begin{equation*}
\begin{gathered}
u=2^{-n},\qquad j_n=\min\{j\ge0:\min_i\ell_{i,j}\le u\},\\
 V_{n,j}=\prod_{i=1}^N\min(u,\ell_{i,j}),\qquad
 \Phi_n(\nu,x)=\sum_{j\ge j_n} V_{n,j}r_j^{-d}\nu(Q_j(x)).
\end{gathered}
\end{equation*}
Here $Q_j(x)$ is the level-$j$ spatial cube. Put
\begin{equation*}
J_n(\nu)=\int\Phi_n(\nu,x)\,\nu(dx),\qquad
         J(\nu)=\|\nu\|^2+J_0(\nu).
\end{equation*}
\begin{theorem}[Inverse-image test]\label{thm:inverse}For $0\le\gamma<N$, the probability of $\dim_P(X^{-1}(F)\cap D)>\gamma$ is comparable to
\begin{equation*}
\left[\inf\left\{ J(\nu):\nu\in\mathcal P(F),\quad
     \limsup_{n\to\infty}\frac{-\log_2\Phi_n(\nu,x)}n>\gamma
                      \quad\text{for }\nu\text{-a.e. }x\right\}\right]^{-1}.
 \tag{29}\label{eq:29}
\end{equation*}
Use the extended-value conventions for logarithms. Constants are uniform in $\gamma$ and in $F$ contained in a fixed bounded box.
\end{theorem}

\paragraph{Comparison on time cubes.} For a positive joint measure $\mu$ on $D\times F$ with spatial marginal $\nu$, let $H$ run over ordinary dyadic parameter cubes of side $u$. Then
\begin{equation*}
J(\nu)\le C\mathcal E(\mu),\qquad
 J_n(\nu)\le C\sum_H\mathcal E(\mu|_{H\times F}).
 \tag{30}\label{eq:30}
\end{equation*}
Both inequalities reverse up to constants for $\mu$ the product of normalized volume on $D$ with $\nu$ (for the second, for all sufficiently large $n$).

To prove the second estimate, first take a measure on one $H$ with spatial marginal $\nu_H$ and compare with $\pi_H$ equal to normalized volume on the entire $H$ times $\nu_H$. Use the translation-invariant kernels on the whole parameter space. At $\epsilon=r_m$, $m\ge j_n$, integration over the second time in $H$ against unnormalized volume gives, uniformly in the first time in $H$, a lower bound
\begin{equation*}
c\sum_{j_n\le j\le m}V_{n,j}r_j^{-d}1_{\{|x-y|\le\sqrt d\,r_j\}}.
\end{equation*}
Here a time ball means $\{v:\rho(v-t)\le r_j\}$. It has volume comparable to $V_{n,j}$ inside $H$. For $j\ge j_n$ at least one side shrinks geometrically. Thus annuli of a fixed number of successive levels have volume at least $cV_{n,j}$ and bounded overlap. This proves the lower bound. For the upper bound use the sum with $C\exp(-c|x-y|^2/r_j^2)$ replacing the indicator. Put smaller lags in the last band and coarser lags in the first. For the latter, all pairs in $H$ have $\rho\le C r_{j_n}$ for sufficiently large $n$, since every side at $j_n$ is at least $a u$ by (1). Finitely many initial $n$ cost fixed factors. Integrating in the two spatial variables and summing the Gaussian grid displacements, the mixed energy against $\pi_H$ is at least $c u^{-N}J_{n,\le m}(\nu_H)$ and the self-energy of $\pi_H$ is at most $C u^{-N}J_{n,\le m}(\nu_H)$, where $J_{n,\le m}$ terminates the defining sum at $m$. Apply Cauchy--Schwarz for the positive form and send $m\to\infty$. Sum over the $O(u^{-N})$ cubes meeting $D$, using Cauchy--Schwarz on the spatial masses $\nu_H(Q)$ for each $Q$. This proves the second inequality. For the product upper bound dominate each restricted measure by a constant times $u^N$ times normalized volume on the full cube times $\nu$. The first comparison follows at $n=0$ for the lower bound, using positivity and the mass term from $\epsilon=1$ on the box. The upper bound for the product follows from the product calculation of Section~\ref{sec:applications.1}, since $V_{0,j}=\prod_i\ell_{i,j}$ for large $j$ and neighboring cubes have bounded degree.

\paragraph{Necessity in (29).} For an admissible $\mu$ in (27), project $\mu|_{G_n}$ to $\nu_n\le\nu$. Then $J_n(\nu_n)\le C 2^{-ns}$ by (30). Except on a set of $\nu_n$-mass at most $2^{-n\delta}$ we have simultaneously
$\nu_n(Q_j(x))\ge 2^{-n\delta}\nu(Q_j(x))$ for all $j\ge j_n$. To verify this, stop at the first violating dyadic cube and sum its mass over the disjoint family. By Markov's inequality also $\Phi_n(\nu_n,x)\le 2^{-n(s-\delta)}$ outside a set of $\nu_n$-mass $O(2^{-n\delta})$. Pulling the exceptions back to $G_n$ gives summable $\mu$-mass. On almost every chain at infinitely many $n$ we obtain $\Phi_n(\nu,x)\le2^{-n(s-2\delta)}$. Choose $s-2\delta>\gamma$.

\paragraph{Sufficiency.} Given $\nu$ in (29) with finite energy, restrict it to the set where the limsup exceeds $s>\gamma$ and normalize. The mass tends to one as $s\downarrow\gamma$. The normalized restriction retains that limsup lower bound. For this new probability $\nu'$ take normalized volume times $\nu'$ and use $G_n=D\times\{x\in F:\Phi_n(\nu',x)\le2^{-ns}\}$. The product estimates in (30) give (27) and control the energy by $C J(\nu')$. This proves (29) by (28).

\subsection{Isotropic fractional Brownian motion}\label{sec:packing.3}

For $N$ parameters of index $H$ put $\alpha=d-N/H$. Use a full box away from zero. Up to constants the energy is $I_\alpha(\nu)$, and the exponent in (29) is
\begin{equation*}
H\limsup_{j\to\infty}
               \frac{-\log_2 \sum_{l\ge j}2^{l\alpha}\nu(Q_l(x))}{j}.
 \tag{31}\label{eq:31}
\end{equation*}
Indeed $j_n=\lceil H n\rceil$ and every large $j$ occurs. Thus the essential supremum is the supremum over probabilities of finite energy of the essential infimum of (31), with empty supremum zero. The same holds conditionally on a hit of positive probability, and (29) divided by $\operatorname{Cap}_\alpha(F)$ estimates each strict conditional tail up to constants.

When $Hd<N$ the sum is comparable to its first term. Since every probability has finite energy, the measure criterion in Section~\ref{sec:packing.1} gives, for nonempty bounded Borel $F$,
\begin{equation*}
\operatorname*{ess\,sup}\dim_P(X^{-1}(F)\cap D)
                   =N-Hd+H\dim_P F.
 \tag{32}\label{eq:32}
\end{equation*}
In fact the probability of exceeding any nonnegative threshold strictly below this value has a uniform positive lower bound for $F$ inside a fixed box. When $Hd\ge N$ and $F$ is $\beta$-regular with $\beta>\alpha$, the answer is $H(\beta-\alpha)$. Regular volume gives the lower bound. The first term in (31) and the measure criterion bound the answer from above by $H(\dim_P F-\alpha)$ when $\dim_P F\ge\alpha$.

\paragraph{Separation at and above criticality.} This gives strict inequality in \cite[(2.17)]{BLX}. For $Hd\ge N$ the unit cube gives answer $N$. Take instead the union of a unit $(d-1)$-cube and a compact polar set of packing dimension $d$. The answer is $N-H$ although the target again has packing dimension $d$. To build the polar set, allow every binary digit in all $d$ coordinates to be free in alternating long blocks, fixing the intervening blocks to zero. If $b_n$ digits per coordinate are free through depth $n$, choose free blocks ending with $b_n/n\to1$, and fixed blocks long enough that each contributes at least one to $\sum_n 2^{-d b_n}$. Fair free digits give packing dimension $d$ by the criterion. At level $n$ at most $C2^{d b_n}$ cubes meet the set, so even the logarithmic energy of every probability diverges by Cauchy--Schwarz. The polar criterion applies, and $d-1>\alpha$ since $H<1$.

The positivity and essential supremum formulas extend to unbounded Borel $F$ by countable exhaustion. The estimates concern the essential supremum and tails, so they allow different dimensions on different successful paths.

\paragraph{Conditioning can leave distinct dimensions.}
Take real fBm on $[1,2]$ and $F=\{0\}\cup[M,M+1]$. Opposite signs at the two endpoints have positive probability. For $M$ large enough a positive part of this event has supremum below $M$ by path continuity. On this part there is a hit, and both inverse dimensions are at most $1-H$ a.s. by the singleton case of (32). On the positive-probability event that the midpoint value belongs to $(M,M+1)$, the inverse contains an interval and both dimensions equal one. This is why the conditional distribution and its essential supremum are distinct objects.

\section{Conditional densities for elliptic heat systems}\label{sec:densities}

We turn to the analytic estimates for Theorem~C. The nonlinearity prevents direct use of Gaussian regression. We will need density bounds even after changing the noise law to favor a large increment. All arguments are on a fixed finite time horizon. Let $P_t$ be the semigroup of $\frac12\partial_{xx}$ on the line, with kernel $G_t$. Take $d$ independent space-time white noises and the continuous mild solution, at positive times, of
\begin{equation*}
\partial_t U=\tfrac12\partial_{xx}U+b(U)+\sigma(U)\dot W,\qquad U(0,\cdot)=u_0.
\end{equation*}
Assume $u_0$ bounded deterministic Borel, $b:\mathbb R^d\to\mathbb R^d$ and $\sigma:\mathbb R^d\to\mathbb R^{d\times d}$ bounded Lipschitz, and
$cI\le A=\sigma\sigma^\top\le CI$. Constants can depend on these data and the horizon. We use the usual white noise filtration, stochastic integral isometry, exponential martingale inequality, and the semigroup restart identity for the mild solution. For restart at a deterministic time this identity follows by stochastic Fubini.

For clarity, our normalization of the mild equation is
\[
 \begin{aligned}
 U(t,x)&=P_t u_0(x)+\int_0^t\!\!\int G_{t-v}(x-w)b(U(v,w))\,dw\,dv\\
       &\qquad+\int_0^t\!\!\int G_{t-v}(x-w)\sigma(U(v,w))\,W(dv\,dw).
 \end{aligned}
\]
Here the stochastic integral is the predictable white noise integral \cite{Walsh}. Existence and uniqueness in the usual space of adapted solutions with bounded second moments on finite time intervals follow by Picard iteration, using $\int G_t^2=Ct^{-1/2}$. Continuity away from zero follows from the kernel increment bounds used below. We use the stochastic integration, martingale and change of measure theorems in their usual completed-filtration versions \cite{Walsh,RY}.

\subsection{Uniform estimates including a drift from a change of law}\label{sec:densities.1}

Allow the additional drift $A(U)f(t,x)$ for deterministic $f\in L^2(dt\,dx;\mathbb R^d)$. Write $B=1+\|f\|_2$. All bounds apply under any law for which the mild equation and its deterministic-time restarts hold with an adapted solution and a driving white noise relative to the filtration. This includes the exponential changes of law below. Constants written $CB^C$ are polynomial in $B$.

\begin{proposition}[Density bounds]\label{prop:density}
Given $\mathcal F_a$, $a<T$, put $m_a(T,x)=P_{T-a}U(a,\cdot)(x)$, $r=(T-a)^{1/4}$. Then $U(T,x)$ has conditional density satisfying
\begin{equation*}
p_{a;T,x}(z)\le CB^C r^{-d}.
 \tag{D1}\label{eq:D1}
\end{equation*}
For $f=0$ we have also
\begin{equation*}
p_{a;T,x}(z)\ge c_R r^{-d}\quad\text{if } |z-m_a(T,x)|\le Rr
 \tag{D2}\label{eq:D2}
\end{equation*}
for every fixed $R<\infty$, with no dependence on the observed profile. For each deterministic $a$, the conditional density has a version measurable in the outcome and $(T,x,z)$, continuous in $z$ almost surely for each fixed $(T,x)$. The bounds hold almost surely at each such pair, simultaneously in $z$. In particular at deterministic times bounded away from zero the unperturbed marginal densities are bounded below uniformly on bounded target boxes.

For $T$ bounded away from zero, $h\ge0$, $T+h$ within the horizon, set
$\rho=h^{1/4}+|y-x|^{1/2}>0$, with $x,y$ in a bounded interval. Under the unperturbed law the joint density at these two parameters satisfies
\begin{equation*}
p_{T,x;T+h,y}(z,z')\le C\rho^{-d}
                  \exp(-c|z-z'|^2/\rho^2).
 \tag{D3}\label{eq:D3}
\end{equation*}
\end{proposition}

Dalang and Pu \cite{DP} prove a sharp two-point bound by Malliavin calculus under smoothness assumptions. For bounded Lipschitz coefficients, Zhao \cite[Lemma 3, (8)--(9), p.~5]{Zhao} compares small-ball probabilities at different radii for one and two observations, with an additional exterior event in the one-point lower estimate. We need a conditional lower bound centered on the entire observed profile evolved by the heat semigroup, and an upper estimate under changes of drift. The latter also yields the off-diagonal Gaussian decay in (D3). Our argument for (D1)--(D3) uses only Lipschitz bounds. On successively shorter final intervals we freeze the coefficients along the deterministic evolution of the observed profile. Adjacent frozen laws have comparable covariances, and the error between their averaged densities is small relative to the current supremum norm. For two points with small time separation we first smooth the second forecast at the scale of the intervening time gap.

\paragraph{Conditional versions.}
For a deterministic time $a$ take a regular conditional law of the solution path given $\mathcal F_a$, in the Polish space of continuous functions on the positive-time domain with locally uniform convergence. Adjoin the initial data separately. The forecasts below are measurable integrals of the path. They can be defined by truncation, with an arbitrary value on the exceptional set where the integral fails to exist. At each deterministic argument the required integrability follows from bounded coefficients, Cauchy--Schwarz for the extra drift and the stochastic isometry. The same convention applies to frozen integrals of the coefficients. Integrating any of the frozen densities against this path law gives a version jointly measurable in the terminal parameters and density arguments. We will take a countable limit of these functions. When integrating over terminal parameters we use Fubini at each fixed conditioning time.

\subsection{Comparing two Gaussian approximations}\label{sec:densities.2}

We prove the smoothing estimate used both for (D1) and for a two-point bound. The first terminal variable is $V_1=U(T,x)$. When a second is used, take
\begin{equation*}
V_2=P_h U(T,\cdot)(y)+\sqrt{\kappa}\,h^{1/4} Z,
\end{equation*}
with $\kappa>0$ fixed and $Z$ an independent standard normal in $\mathbb R^d$, unrevealed in the filtration. At $h=0$ use $P_0=I$. Work backwards from $T$ with remaining length $l^4$, $s=T-l^4$, using the kernels
\begin{equation*}
K_1(v,w)=G_{T-v}(x-w),\qquad K_2(v,w)=G_{T+h-v}(y-w)
 \quad(s<v<T).
\end{equation*}
Write $D_l$ for the diagonal scaling with blocks $l I_d$ and, if present, $(l+h^{1/4})I_d$. In the two-variable case require $l\le c_{\rm sep}\sqrt{|x-y|}$, $x\ne y$, for a small fixed $c_{\rm sep}$. The terminal vector is the sum of the profile predictions $m_s(T,x),m_s(T+h,y)$, the respective integrals with kernels $K_i$ against the drift and noise from $s$ to $T$, and the independent normal term. Freeze the coefficients at
\begin{equation*}
u^s(v,w)=P_{v-s}U(s,\cdot)(w).
\end{equation*}
Conditional on $\mathcal F_s$ the resulting vector has a normal density $q_s$, with mean $a_s$ equal to the predictions plus frozen drift integrals, and covariance $\Sigma_s$ from the frozen noise integrals and the independent normal. The same convention applies to the single variable.

\paragraph{Covariances.} Uniformly in the frozen profile,
$cD_l^2\le\Sigma_s\le CD_l^2$. The same bounds with adjusted constants hold for the covariance from the remaining interval $(s',T)$ plus the independent normal, $s'=T-(l/2)^4$, whether frozen at $s$ or $s'$. In fact $\int K_1^2\asymp l^2$ and $\int K_2^2\asymp\sqrt{h+l^4}-\sqrt h$ on the full interval. When $h\le l^4$ the spatial $L^2$ correlation at each $v$ between the two kernels is bounded by
$\exp(-|x-y|^2/(2(2(T-v)+h)))$, from the explicit Gaussian product. This gives a strict gap by the separation hypothesis. When $h> l^4$, the added covariance $\kappa\sqrt h\,I_d$ controls the second component and the first has variance of order $l^2$. More explicitly, after scaling by $D_l^{-1}$ the noise map of the second component has bounded norm, the first has smallest singular value bounded below, and the independent term controls the second input. The triangle inequality thus controls both inputs. Ellipticity permits replacing the covariance quadratic form of the noise by $\int|K_1 v_1+K_2 v_2|^2$ for arbitrary coefficient vectors $v_i$, up to constants. These estimates are uniform as $h\downarrow0$. In detail, on a remaining interval of length $b^4$ with $b=l$ or $l/2$, and for $h\le l^4$,
\[
 \int K_2^2\asymp \frac{b^4}{\sqrt{h+b^4}+\sqrt h}\asymp l^2.
\]
The spatial correlation is at most $\exp(-1/(6c_{\rm sep}^4))$ throughout that interval. If $h>l^4$, the independent term after normalization has second-block variance $\kappa\sqrt h/(l+h^{1/4})^2\ge\kappa/4$ while the first kernel has squared norm comparable to $l^2$ before normalization. Thus the same covariance interval $[cI,CI]$ after scaling works at every iteration, including $h=0$.

\paragraph{Comparison.} For every fixed large integer $N$,
\begin{equation*}
\left|\mathbb E(q_{s'}(z)\mid\mathcal F_s)-q_s(z)\right|
 \le C_N B^{C_N} l\,(\det D_l)^{-1}
       (1+|D_l^{-1}(z-a_s)|)^{-N}.
 \tag{D4}\label{eq:D4}
\end{equation*}
Here and below $z$ can denote the full vector of arguments. To verify this, condition the old frozen approximation further on $\mathcal F_{s'}$. Its conditional law is Gaussian with mean $a^0$ given by $a_s$ plus the old frozen noise integral through $s'$, and covariance $\Sigma^0$ from its remaining part. The new approximation has parameters $a^1=a_{s'},\Sigma^1=\Sigma_{s'}$. In this comparison write $\|Y\|_{p,s}=(\mathbb E[|Y|^p\mid\mathcal F_s])^{1/p}$. For each fixed $p\ge2$ we have
\begin{equation*}
\begin{aligned}
 \|D_l^{-1}(a^1-a^0)\|_{p,s}+
 \|D_l^{-1}(\Sigma^1-\Sigma^0)D_l^{-1}\|_{p,s}&\le C_p B^2 l,\\
 \|D_l^{-1}(a^0-a_s)\|_{p,s} &\le C_p.
 \end{aligned}
\end{equation*}
To prove these bounds, write $b_f(u;v,w)=b(u)+A(u)f(v,w)$. For each $(v,w)$ with $s\le v\le T$ the restart identity gives
\[
 \|U(v,w)-u^s(v,w)\|_{p,s}
 \le C_p\big((v-s)^{1/4}+(v-s)+\|f\|_2(v-s)^{1/4}\big)
 \le C_p B l .
\]
The three terms come from the stochastic integral, the bounded drift and Cauchy--Schwarz for the extra drift. The conditional martingale inequality follows by applying the ordinary inequality to the integral multiplied by any $\mathcal F_s$-event indicator. The estimate is uniform in the observed profile and in $w$ and is used under the space-time integrals by Fubini. For $v\ge s'$,
\[
 u^{s'}(v,\cdot)-u^s(v,\cdot)
       = P_{v-s'}\big(U(s',\cdot)-u^s(s',\cdot)\big),
\]
so the same estimate follows by conditional Minkowski and the mass bound on the semigroup.

For precision, put $\widetilde u=U$ before $s'$ and $\widetilde u=u^{s'}$ afterwards. The semigroup identity cancels the profile at $s$ for both terminal times. In block $i$ the remaining difference of means is
\[
 \begin{aligned}
 a_i^1-a_i^0
 &=\int_s^{s'}\!\!\int K_i\big(\sigma(U)-\sigma(u^s)\big)\,dW\\
 &\quad+\int_s^T\!\!\int K_i\big(b_f(\widetilde u;v,w)-b_f(u^s;v,w)\big)\,dw\,dv .
 \end{aligned}
\]
By the conditional martingale inequality and Minkowski the first term costs at most
\[
 C_p\left(\int_s^{s'}\!\!\int K_i^2
       \|\sigma(U)-\sigma(u^s)\|_{p,s}^2\,dw\,dv\right)^{1/2}
       \le C_p Bl\|K_i\|_2 .
\]
The second costs $C_p Bl(l^4+\|f\|_2\|K_i\|_2)$ by the Lipschitz bounds. The covariance difference in block $(i,j)$ is the integral over $(s',T)$ of $K_i K_j(A(u^{s'})-A(u^s))$, with conditional norm at most $C_p Bl\|K_i\|_2\|K_j\|_2$. Each $\|K_i\|_2$ is bounded by a constant times the corresponding diagonal scale in $D_l$. Finally $a^0-a_s$ is a frozen Gaussian integral with bounded covariance after scaling. These facts prove the displayed moment bounds without any modulus of continuity of the initial profile.

After normalization interpolate the two means and covariances along a segment. First derivatives of the Gaussian density in these parameters are bounded by $C_N(1+|z_{\rm norm}-a_{\rm norm}|)^{-N}$ on this covariance range. Moving the center in this estimate to $a_s$ costs a factor bounded by
$(1+|D_l^{-1}(a^0-a_s)|+|D_l^{-1}(a^1-a^0)|)^N$.
Hölder's inequality and the preceding moments give (D4) after restoring the determinant. The conditional average of the old density is exactly $q_s$.

\begin{lemma}[Iteration of the frozen densities]\label{lem:iterate}
Fix $a<T$. Choose $l_0>0$ so that $T-l_0^4\ge a$ and, in the two-point case, $l_0\le c_{\rm sep}\sqrt{|x-y|}$. Let $l_j=2^{-j}l_0$ and $F_l(z)=\mathbb E[q_{T-l^4}(z)\mid\mathcal F_a]$ for $l=l_j$. The same assertions hold with unconditional expectation. There are constants $C_0,\tau$ independent of the profile, $f$, $j$ and $h$ such that, with $\Lambda=C_0 B^\tau$,
\begin{equation*}
 \|F_{l/2}-F_l\|_\infty\le\Lambda l\|F_l\|_\infty .
 \tag{D5}\label{eq:D5}
\end{equation*}
The sequence converges uniformly to a version $F$ of the corresponding density of the terminal vector, and
\[
 \|F\|_\infty\le e^{2\Lambda l_0}\|F_{l_0}\|_\infty,\qquad
 \|F-F_{l_0}\|_\infty\le 2\Lambda l_0 e^{2\Lambda l_0}\|F_{l_0}\|_\infty .
\]
\end{lemma}

\begin{proof}
Write $s=T-l^4$. For $N>2d$ fixed, put
\[
 J_l(z)=(\det D_l)^{-1}(1+|D_l^{-1}z|)^{-N}.
\]
The change of variables $z=D_l w$ gives $\|J_l\|_1\le C_N$. By the scaled covariance bounds, $q_s$ assigns mass at least $c>0$ to $|D_l^{-1}(w-a_s)|\le1$. There $J_l(z-w)\ge 2^{-N}J_l(z-a_s)$. Thus $J_l(z-a_s)\le C(J_l*q_s)(z)$ for every realization of the frozen parameters. Conditional Tonelli gives
\[
 \begin{aligned}
 \mathbb E[J_l(z-a_s)\mid\mathcal F_a]
 &\le C\int J_l(z-w)\mathbb E[q_s(w)\mid\mathcal F_a]\,dw\\
 &= C(J_l*F_l)(z)
 \le C\|J_l\|_1\|F_l\|_\infty .
 \end{aligned}
\]
Take the conditional expectation of (D4) at time $a$ and apply the tower property. This proves (D5), with $\tau$ the fixed power in (D4). At fixed width the covariance bounds give deterministic bounds on the frozen densities and their derivatives in $z$. Thus their conditional averages have continuous versions and countably many dense test points suffice along the entire iteration.

Iterating (D5) gives
\[
 \|F_{l_j}\|_\infty
 \le \|F_{l_0}\|_\infty\prod_{i=0}^{j-1}(1+\Lambda l_i)
 \le \|F_{l_0}\|_\infty\exp\Big(\Lambda\sum_{i\ge0} l_i\Big)
 =e^{2\Lambda l_0}\|F_{l_0}\|_\infty .
\]
In particular,
\[
 \sum_{j\ge0}\|F_{l_{j+1}}-F_{l_j}\|_\infty
 \le 2\Lambda l_0 e^{2\Lambda l_0}\|F_{l_0}\|_\infty .
\]

The uniform limit is continuous. With the same independent normal in the true and frozen vectors, their difference has conditional $L^2$ norm at most $CB l_j$ given $\mathcal F_{T-l_j^4}$ by the terminal integral bounds. The tower property gives the same estimate at time $a$. Hence against each compactly supported Lipschitz function the integrals of $F_{l_j}$ converge to the conditional expectation for the true vector. A countable determining family identifies the limit as its conditional density. For the measurable version take the pointwise lower limit, setting nonfinite values to zero. The starting widths below are measurable functions of the deterministic data.
\end{proof}

\subsection{One-point bounds and exponential tilting}\label{sec:densities.3}

For one point apply Lemma~\ref{lem:iterate} with $l_0=\min(r,c B^{-\tau})$. This keeps $2\Lambda l_0\le 2C_0 c$ uniformly in the drift. On the finite horizon the initial conditional mixture costs at most $C l_0^{-d}\le C'B^{\tau d}r^{-d}$, so (D1) has only polynomial dependence on $B$. With $f=0$ and $r$ sufficiently small start at $l_0=r$. The first density has mean within $Cr^4$ of $m_a(T,x)$ and covariance comparable to $r^2 I$. On $|z-m_a|\le Rr$ its lower bound $c_R r^{-d}$ survives the $O(r)r^{-d}$ total error when $r$ is small enough depending on $R$.

\paragraph{A lower bound throughout the forecast ball.}
For arbitrary $r$ subdivide at times
\[
 t_i=T-r^4(1-i/n)^2,\qquad 0\le i\le n,\qquad \delta=r/\sqrt n .
\]
For $M_v=P_{T-v}U(v,\cdot)(x)$ the step $M_{t_i}-M_{t_{i-1}}$ contains the kernel $G_{T-v}(x-w)$ on that step. Its squared integral is comparable to $\sqrt{T-t_{i-1}}-\sqrt{T-t_i}=\delta^2$. Conditional on $\mathcal F_{t_{i-1}}$, freeze the diffusion along $u^{t_{i-1}}$ and call the resulting centered Gaussian increment $Z_i$. Its covariance is between $c\delta^2 I$ and $C\delta^2 I$. The step has length at most $2r^4/n$, so the restart bound for the noise error and the bounded drift give
\[
 \delta^{-1}\|M_{t_i}-M_{t_{i-1}}-Z_i\|_{2,t_{i-1}}
 \le C\left((2r^4/n)^{1/4}+\frac{2r^4}{n\delta}\right).
\]
This tends to zero uniformly over the time horizon and all profiles.

Fix $w$ with $|w|\le Rr$ and let $y_i=m_a(T,x)+iw/n$, which is $\mathcal F_a$-measurable. Take $n\ge R^2$ so that successive waypoints are at distance at most $\delta$. On $|M_{t_{i-1}}-y_{i-1}|\le\delta$, the conditional probability that $M_{t_{i-1}}+Z_i$ lands within $\delta/2$ of $y_i$ is at least a constant $c_*>0$ by the covariance bounds. Choose $n$ large enough for Chebyshev's inequality to bound the conditional probability of error larger than $\delta/2$ by $c_*/2$. Thus with conditional probability at least $(c_*/2)^{n-1}$ given $\mathcal F_a$, each of the first $n-1$ waypoints is reached within $\delta$.

On this event $|M_{t_{n-1}}-y_n|\le2\delta$. The final interval has length $\delta^4$. Increase $n$ once for the small-scale estimate at radius three. It gives density at least $c_3\delta^{-d}$ throughout $B(y_n,\delta)$ given $\mathcal F_{t_{n-1}}$. By conditioning back to $a$, the density there is at least $(c_*/2)^{n-1}c_3\delta^{-d}$. Equivalently, first integrate against nonnegative tests on this $\mathcal F_a$-measurable ball and then use continuity of the density. Apply this to a finite deterministic $\delta/2$-net of offsets $w$ in the ball of radius $Rr$. The translated balls cover the entire forecast ball, proving (D2) with $n$ depending only on $R$ and the fixed data.

\paragraph{Tilting the noise.}
For the changes of law we use the exponential martingale argument. The shift can depend on the field and the new driving noise is white relative to the same filtration. For deterministic vector $g$ on the noise domain write
\begin{equation*}
N_g=\int g^\top \sigma(U)\,dW,\qquad
 D_g=\exp(N_g-\tfrac12\int |\sigma(U)^\top g|^2).
\end{equation*}
Under the current law $W$ denotes its driving noise. The quadratic variation is bounded by $C\|g\|_2^2$. Thus $D_g$ has mean one by Novikov's criterion. For any finite orthonormal system of spatial test functions, Girsanov's theorem makes the drift-corrected projections continuous local martingales with their original deterministic covariations. L\'evy's characterization gives independent Brownian motions. Passing through a countable orthonormal basis gives white noise, and approximation by simple integrands gives the drift substitution for the stochastic convolutions. In particular the equation under the tilted law has driving noise $W-\sigma(U)^\top g\,dv\,dw$ and extra drift $A(U)(f+g)$ in place of $A(U)f$. If $g$ is supported after $a$, the law on $\mathcal F_a$ is unchanged.

For $g$ equal to a signed coordinate times $\theta G_{T-v}(x-w)1_{a<v<T}/r$, the identity for $U(T,x)$ implies
\begin{equation*}
D_g\ge\exp\{\theta\, e\cdot(U(T,x)-m_a)/r-C B|\theta|-C\theta^2\},
\end{equation*}
with $e$ the signed coordinate vector. Indeed the two drift terms in these units are bounded by $CB$. Apply (D1) under the tilted law, whose new norm parameter is at most $B+C|\theta|$. Compare the conditional measures on Borel sets and optimize over a countable dense set of $\theta\ge0$ and the signed coordinates. Absorbing polynomial factors gives
\begin{equation*}
p_{a;T,x}(z)\le C e^{CB^2}r^{-d}\exp(-c|z-m_a|^2/r^2).
 \tag{D6}\label{eq:D6}
\end{equation*}
The same argument without conditioning, from $f=0$, gives a useful estimate for \emph{any} deterministic $g$ with $\|g\|_2\le1$, any Borel $D_0\subset\mathbb R^d$, and $T$ bounded away from zero. For $u\ge0$ we have
\begin{equation*}
\mathbb P\{U(T,x)\in D_0,\ |N_g|>u\}
          \le C |D_0| e^{-cu^2}.
 \tag{D7}\label{eq:D7}
\end{equation*}
Indeed on $\{\pm N_g>u\}$ the likelihood ratio $D_{\pm\theta g}$ is at least $\exp(\theta u-C\theta^2)$ for $\theta\ge0$. By (D1) the tilted probability of a visit to $D_0$ is at most $C(1+\theta)^{\tau d}|D_0|$, even when $g$ extends past $T$. Choose $\theta=c_1u$ with $c_1$ small. The factor $(1+c_1u)^{\tau d}$ is absorbed by half the exponential decay. Summing over the two signs gives (D7) with the full volume factor.

\subsection{Two-point estimate}\label{sec:densities.4}

First work with arbitrary $f$. If $h^{1/4}\ge\sqrt{|x-y|}$, conditioning at $T$ and using (D1) twice bounds the pair density by $CB^C\rho^{-d}$. Otherwise use (D5) for the vector $(V_1,V_2)$ with fixed $\kappa>0$, starting with
\begin{equation*}
l_0=c B^{-\tau}\min(1,\sqrt{|x-y|}),\qquad s_0=T-l_0^4,
\end{equation*}
small enough for the covariance condition and for $s_0>0$. Its initial density in expectation is bounded by
\begin{equation*}
C l_0^{-d}(l_0+h^{1/4})^{-d}
 \mathbb E \exp(-c|z-a_{s_0,1}|^2/l_0^2).
\end{equation*}
The last factor is at most $CB^C l_0^d$. Indeed the true first terminal value is within $C B l_0$ of the first frozen mean with conditional probability at least $1/2$ by the restart estimates. For each $j\ge1$, the event $|z-a_{s_0,1}|\le j l_0$ therefore has probability at most twice the probability of $|z-U(T,x)|\le(j+C B)l_0$, bounded by $CB^C (j+C B)^d l_0^d$ using (D1) from zero. Sum shells. Thus the factor $l_0^{-d}$ cancels. Since $\rho\le2\sqrt{|x-y|}$ in this case and the spatial interval is bounded, $(l_0+h^{1/4})^{-d}\le C B^{\tau d}\rho^{-d}$. By (D5) the auxiliary pair density is at most $CB^C\rho^{-d}$. This argument stays uniform through $h=0$, even though the independent Gaussian smoothing vanishes there.

For $h=0$ this is the actual pair. For $h>0$ condition at $T$ and apply (D6) to the second variable. Its conditional law is dominated by $Ce^{CB^2}$ times that of $V_2$ for a fixed sufficiently large $\kappa$. Thus in every case the true pair density is bounded by $Ce^{CB^2}\rho^{-d}$.

Finally return to $f=0$. The difference between the two values equals the stochastic integral against the difference of their heat kernels plus an error bounded by $C\rho$. Indeed the initial convolution is smooth away from zero and the integrated absolute kernel difference on the finite horizon is at most $C(|x-y|+h(1+|\log h|))$ for $0<h\le1$, by the $L^1$ norms of the spatial and temporal derivatives. The kernel difference has $L^2$ norm at most $C\rho$ by the heat metric estimate in Section~\ref{sec:applications.5}. Tilt by $\theta$ times this signed difference in a coordinate, divided by $\rho$. Using the tilted pair bound and comparing measures as for (D6) gives the original density bound
\begin{equation*}
C\rho^{-d}\exp(C(1+\theta^2)-\theta\,e\cdot(z'-z)/\rho).
\end{equation*}
Optimize to obtain (D3).\qed

\section{Hitting and inverse images for nonlinear heat systems}\label{sec:heat}

Consider the system on the line
\begin{equation*}
\partial_t U=\tfrac12\partial_{xx}U+b(U)+\sigma(U)\dot W
\end{equation*}
with bounded deterministic Borel initial function, $d$ independent space-time white noises, bounded globally Lipschitz $b,\sigma$ and uniformly positive definite $\sigma\sigma^\top$. The diffusion matrix may couple all components. Let $D=[a,b_0]\times[c_0,c_1]$ have interior and $a>0$. Write $\alpha=d-6$.

\begin{theorem}[Value capacity and selection energy]\label{thm:heat}
For every Borel $F\subset[-M,M]^d$,
\begin{equation*}
\mathbb P\{U(D)\cap F\ne\varnothing\}\asymp\operatorname{Cap}_{\alpha}(F).
 \tag{H1}\label{eq:H1}
\end{equation*}
Constants depend on $D,M$ and the system bounds. Section~\ref{sec:heat.5} treats Neumann intervals and Dirichlet interior boxes. Use the kernels of Section~\ref{sec:intro}. In particular every point is polar in dimension six, and for every bounded Borel target the entire zero-logarithmic-capacity criterion holds there. Countable exhaustion gives the positivity test on unbounded targets.

For any measurable selection of a visited value in the box on any event of probability $p$, its unnormalized law $\mu$ satisfies
\begin{equation*}
I_\alpha(\mu)\le Cp .
 \tag{H2}\label{eq:H2}
\end{equation*}
\end{theorem}
The proof only conditions in the forward time direction. After verifying the density and simultaneous-visit estimates we recover the energy by stopping on the tree of dyadic value cubes.

\paragraph{Uniformity of the estimates.}
The auxiliary drift $A(U)f$ of Section~\ref{sec:densities} enters (D1) polynomially in $B=1+\|f\|_2$ and (D6) through $e^{CB^2}$. We use (D2), (D3) and (D7) at $f=0$. For fixed system bounds and parameter boxes the constants in (H4) are uniform in the cube, the level and the prescribed list. The constants in (H2) and (H5) are uniform in the selection, its success probability and the energy truncation. Section~\ref{sec:heat.5} specifies how the spatial boundary affects these estimates.

For $d=6$ the two-sided bound in the interior is due to Zhao \cite[Theorem 1, pp.~2 and 6--8]{Zhao}, whose upper bound assumes only ellipticity on the target. To see the issue at $d>6$, a bound on the frequency of large errors on every initial segment can control an unweighted count. Here the factor $r_j^{6-d}$ can place most of the energy on a very sparse subsequence. We need the volume factor and the exceptional probability simultaneously for an arbitrary prescribed list. The use of (D7) below gives this product bound.

\subsection{Density inputs and occupation}\label{sec:heat.1}

Write $v=(t,x)$, $v'=(s,y)$ and $\rho(v,v')=|t-s|^{1/4}+|x-y|^{1/2}$. We use the estimates of Section~\ref{sec:densities} on a fixed slightly larger rectangle with times away from zero. In particular the density at time $t+h$ and position $y$ given $\mathcal F_t$ is at least $c_R h^{-d/4}$ within distance $Rh^{1/4}$ of $P_h U(t,\cdot)(y)$. The latter is the heat flow prediction, without the later drift.

Let $r_j=2^{-j}$, let $Q_j(z)$ denote the spatial \emph{value} cube containing $z$ in the half-open dyadic grid of side $r_j$, and set
\begin{equation*}
I_m^*(\mu)=\|\mu\|^2+
     \sum_{j=1}^m r_j^{6-d}\sum_Q\mu(Q)^2 .
\end{equation*}
For $\epsilon=r_m$ and positive $\mu$ in the box define
\begin{equation*}
Y_\epsilon(D')=\int_{D'}\!\int p_{\epsilon^2}(U(v)-z)\,\mu(dz)\,dv,
\end{equation*}
where $p_w$ has covariance $wI_d$. For $D'$ equal to $D$ or its enlargement,
\begin{equation*}
\mathbb E Y_\epsilon(D')\asymp\|\mu\|,\qquad
 \mathbb E Y_\epsilon(D')^2\le C I_m^*(\mu).
 \tag{H3}\label{eq:H3}
\end{equation*}
The first follows from (D1)--(D2). For the second, convolution in (D3) gives $C q^{-d}\exp(-c|z-z'|^2/q^2)$, $q=\rho+\epsilon$. Each band $r_j/2<q\le r_j$ has parameter volume at most $C r_j^6$ for fixed $v$. Summing over pairs of cubes at level $j$ costs at most $C\sum_Q\mu(Q)^2$ after removing the factor $r_j^{6-d}$, by the summable Gaussian tail in the grid displacement and $2uv\le u^2+v^2$. Coarser scales cost $O(\|\mu\|^2)$.

To compare the limit of $I_m^*$ with $I_\alpha$, use the diameter of a cube for one direction and the finitely many neighbors for the other, summing geometrically for $\alpha>0$ and counting levels for $\alpha=0$. For $\alpha<0$ the sum is bounded by a constant times squared mass. Thus (H3) and the second moment argument on compact targets give the lower bound of (H1) by the compact restriction argument of Section~\ref{sec:graph.3}. Only $d\ge6$ needs attention for the upper bound.

\subsection{A simultaneous visit and prediction estimate}\label{sec:heat.2}

Fix $\lambda\in[1,2]$, $\eta\in[0,1]$. Put
\begin{equation*}
h_j=\lambda r_j^4,\quad z_j=\eta r_j^2,\quad
 D_j(t,x)=r_j^{-1}\big(P_{h_j}U(t,\cdot)(x+z_j)-U(t,x)\big).
\end{equation*}
All bounds below are uniform in $\lambda,\eta$. Use continuous versions of these predictions. The semigroup and stochastic Fubini give the convolution formulas below at deterministic parameters. Continuity on compact sets follows by kernel estimates, or directly by convolution since the solution has at most polynomial spatial growth on positive compact time intervals a.s. For the latter, uniform moment bounds for unit-box suprema follow from the increment estimates below and dyadic chaining, then sum the tail bounds over integer translates.

\paragraph{Kernel bounds.} Write $K_{t,x}(s,y)=1_{0<s<t}G_{t-s}(x-y)$ and let $K^j_{t,x}$ be the same kernel with $G_{t+h_j-s}(x+z_j-y)$ on the same support. A scalar component of an increment is the sum of an initial term, a bounded drift integral, and $N_g=\int g^\top\sigma(U)\,dW$ for a deterministic vector kernel. For each $K$ or $K^j$ the kernel difference between $v,v'$ has $L^2$ norm at most $C\rho(v,v')$. For $K$ this is the heat metric bound and for $K^j$ it follows by spatial convolution and translation. The corresponding drift differences are at most $C\rho$ by integrated $L^1$ bounds as in the proof of (D3), also preserved by convolution. The initial terms are smooth with uniform derivative bounds. For $K^j-K$ the integrated $L^1$ bound is $C(r_j^2+r_j^4(1+|\log r_j|))$, and the initial difference is $O(r_j^2)$.

We use the past-noise kernel estimate in Zhao's proof of \cite[Lemma 4, p.~6]{Zhao}. His normalized increments also have terms from later noise, and his translation argument controls an additional family of Gaussian variables. For the present predictions only the past-noise difference is needed. We include the estimate to specify its uniformity for the shorter spatial shifts in Section~\ref{sec:heat.4}.

\begin{lemma}[Gram bound for the prediction kernels]\label{lem:gram}
For fixed $v$ put $g_j=(K^j_v-K_v)/r_j$. Uniformly for $h_j\in[r_j^4,2r_j^4]$, $|z_j|\le r_j^2$, every finite index set $S$ and $a_j\in\mathbb R^d$,
\[
 \left\|\sum_{j\in S}a_jg_j\right\|_{L^2(ds\,dy)}^2
                        \le C\sum_{j\in S}|a_j|^2 .
\]
\end{lemma}
\begin{proof}
At lag $w=t-s>0$ the unnormalized spatial $L^2$ norm is at most
\begin{equation*}
C w^{-1/4}\min(1,r_j^2/\sqrt w).
\end{equation*}
Use the norms of $G_w,\partial_x G_w,\partial_w G_w$ and split at $w=r_j^4$. For scales $r\le R$, an upper bound on the absolute inner product after normalization is a constant times
\[
 \frac1{rR}\left(\int_0^{r^4} w^{-1/2}\,dw+
 r^2\int_{r^4}^{R^4}w^{-1}\,dw+
 r^2R^2\int_{R^4}^\infty w^{-3/2}\,dw\right)
 \le C\frac rR\left(1+\log\frac Rr\right).
\]
The absolute row sums of the Gram matrix are therefore at most $C\sum_{l\ge0}(1+l)2^{-l}$, even after restriction to a sparse list. Expand the squared norm and use $2|a_i||a_j|\le|a_i|^2+|a_j|^2$.
\end{proof}

\begin{lemma}[A visit with large errors on a prescribed list]\label{lem:prediction}
For a value cube $Q$ of side $r_n$, a deterministic $S\subset\{1,\ldots,n\}$ of cardinality $k$, and a sufficiently large fixed $L$,
\begin{equation*}
\mathbb P\left\{\exists v\in D:\ U(v)\in\overline Q,\quad
            \#\{j\in S:|D_j(v)|>L\}\ge k/2\right\}
             \le C r_n^{d-6}e^{-ck}.
 \tag{H4}\label{eq:H4}
\end{equation*}
\end{lemma}

\begin{proof}
\emph{Keeping the volume factor.} Cover $D$ by $O(r_n^{-6})$ boxes with widths $r_n^4,r_n^2$. In one such box with anchor $v_0$, let $A_0=\{U(v_0)\in D_0\}$ for any deterministic Borel $D_0$. By (D7), for any deterministic $g$ of norm at most one,
\begin{equation*}
\mathbb P(A_0,\ |N_g|>u)\le C|D_0|e^{-cu^2}.
\end{equation*}
A $1/2$-net on the unit sphere in dimension $dk$ has at most $5^{dk}$ points. By Lemma~\ref{lem:gram} each linear combination of the noise terms along a net vector is $N_g$ for a deterministic $g$ of norm at most $C$. The non-noise vector has norm at most $C\sqrt{k}$. Thus for large $u$ the union bound costs at most $C |D_0|5^{dk}\exp(-c u^2 k)$, giving
\begin{equation*}
\mathbb P\{A_0,\ |(D_j(v_0))_{j\in S}|>u\sqrt k\}
                     \le C |D_0| e^{-c u^2 k}
\end{equation*}
for $k\ge1$ and large $u$.

Write $\operatorname{osc}_0 V$ for the supremum on this box of $|V(v)-V(v_0)|$. Uniformly for $j\le n$,
\[
 \mathbb P\{A_0,\ \operatorname{osc}_0 U>ur_n\}
 +\mathbb P\{A_0,\ \operatorname{osc}_0 D_j>ur_n/r_j\}
                    \le C |D_0| e^{-cu^2}.
\] To see this use dyadic subdivision of both rescaled axes. At depth $l$ there are $O(4^l)$ adjacent increments of kernel norm and non-noise bound at most $C2^{-l/4}$ times the indicated scale. Allocate thresholds proportional to $u2^{-l/8}$ and sum (D7). The sum over $j\in S$ of the $D_j$ oscillations has that tail at threshold $C u$ by taking thresholds $u\,2^{-(n-j)/2}$ and summing over $j$. If at some point at least $k/2$ predictions exceed $L$, the vector norm there exceeds $L\sqrt{k/2}$. Either the norm at the anchor or the sum of the oscillations then exceeds half this threshold. For $L$ sufficiently large the joint probability with $A_0$ is at most $C |D_0|e^{-ck}$. For $k=0$ use (D1).

Split the oscillation of $U$ from $v_0$ into bands $[l r_n,(l+1)r_n)$, $l\ge0$. On the band indexed by $l$, a visit forces the anchor into the ball $D_0$ of radius $(l+1+\sqrt d)r_n$ about the cube center. Take the minimum of the two joint bounds for this ball to get
$C(l+1)^d r_n^d\min(e^{-cl^2},e^{-ck})$.
Bounding the minimum by the geometric mean and summing in $l$ gives $Cr_n^d e^{-c'k}$ per box. Summing over the parameter boxes proves (H4).
\end{proof}

\subsection{After a visit}\label{sec:heat.3}

The list in Lemma~\ref{lem:prediction} must be specified before seeing the path. We now show how to choose the lists from the law of a selected value. The formulation will also apply to small parameter squares.

\begin{lemma}[Summation on the tree of values]\label{lem:tree}
Let $Z$ be selected on an event $A$ of probability $p>0$ and put $\mu(Q)=\mathbb P(A,Z\in Q)$. On $A$ let $B_j$ indicate a bad prediction at level $j$ in a finite interval of levels $\mathcal I$. Suppose there are deterministic $b_n>0$ such that for every $n\in\mathcal I$, level-$n$ cube $Q$ and deterministic $S\subset\mathcal I\cap(-\infty,n]$,
\[
 \mathbb P\Big(A,\ Z\in Q,\ \sum_{j\in S}B_j\ge |S|/2\Big)
                  \le C b_n e^{-c|S|}.
\]
Then for $v_j(z)=\mu(Q_j(z))/b_j$,
\[
 \mathbb E\Big[1_A\sum_{j\in\mathcal I}v_j(Z)\Big]
 \le C' p +4\,\mathbb E\Big[1_A\sum_{j\in\mathcal I}v_j(Z)(1-B_j)\Big] ,
\]
where $C'$ depends only on $C,c$.
\end{lemma}
\begin{proof}
The empty list gives $v_j\le C$. Split the positive weights into bands $[2^{-l-1},2^{-l})$, with $l$ bounded below by a fixed integer. For one band, stop each branch at its $k$th occurrence. The stopped cubes $\mathcal Q_{l,k}$ are disjoint since no descendant can be the $k$th occurrence again. Each stopped cube $Q$ of level $n(Q)$ satisfies $\mu(Q)\ge 2^{-l-1}b_{n(Q)}$. The levels of all $k$ occurrences are determined by $Q$ and its ancestors, so the hypothesis applies with this deterministic list.

Let $J_l$ be the largest $k$ reached on the branch of $Z$ with at least half of its first $k$ occurrences bad, taking zero if none qualify. The conditional probability given $A$ that $k$ qualifies is at most
\[
 \frac Cp\sum_{Q\in\mathcal Q_{l,k}} b_{n(Q)}e^{-ck}
 \le \frac{2C\,2^l}{p}e^{-ck}\sum_{Q\in\mathcal Q_{l,k}}\mu(Q)
 \le 2C\,2^l e^{-ck}.
\]
Summing over counts at least $k$ gives $\mathbb P(J_l\ge k\mid A)\le\min(1,C'2^le^{-ck})$. Splitting the tail sum at a sufficiently large multiple of $1+l^+$ yields $\mathbb E(J_l\mid A)\le C''(1+l^+)$. If the number of occurrences exceeds twice the good count, the last occurrence qualifies. Thus the total weight in this band is bounded by four times its good weight plus $2^{-l}J_l$. Sum over $l$ using $\sum_{l\ge0}2^{-l}(1+l)<\infty$.
\end{proof}

\paragraph{Good predictions and occupation.}
Take a selection $V=(T,X)\in D$ on an event $A$ of probability $p>0$, with selected value $Z=U(V)$ of unnormalized law $\mu$. Put
\begin{equation*}
w_j(z)=r_j^{6-d}\mu(Q_j(z)).
\end{equation*}
By (H4) with empty list, the weights are bounded uniformly. Fix $m$, $\epsilon=r_m$, and enlarge $D$ by one at the upper time end and both spatial ends to get $D'$. Set
\begin{equation*}
Y^*=\sup_{t\in[a,b_0]\cap\mathbb Q}
              \mathbb E[Y_\epsilon(D')\mid\mathcal F_t].
\end{equation*}
Doob's inequality on finite lists and (H3) give $\mathbb E (Y^*)^2\le C I_m^*(\mu)$.

\paragraph{One event for all spatial choices.}
At a fixed rational $t$ condition on $\mathcal F_t$ using the path law of Section~\ref{sec:densities.1}. For almost every future parameter $(s,w)\in D'$ with $r_j^4\le s-t\le2r_j^4$, $j\le m$, and all $y$ we have
\[
 \mathbb E[p_{\epsilon^2}(U(s,w)-y)\mid\mathcal F_t]\ge c_L r_j^{-d}
 \quad\text{if}\quad
 |P_{s-t}U(t,\cdot)(w)-y|<(L+2\sqrt d+1)r_j .
\]
Indeed (D2) with one extra unit of radius bounds the density on the ball of radius $r_j$ about $y$. The mollifier assigns this ball mass at least a fixed constant because $\epsilon\le r_j$. The path law gives a common version for all centers $y$. Conditional Fubini and the countability of rational times and integer levels give one full-probability event on which these assertions and the integral formula for the conditional expectation of $Y_\epsilon(D')$ hold.

Work on this event. For every $x$ in the spatial interval the maps
\[
  (\lambda,\eta)\longmapsto(t+\lambda r_j^4,x+\eta r_j^2),
       \qquad (\lambda,\eta)\in[1,2]\times[0,1],
\]
have Jacobian $r_j^6$ and disjoint images for distinct $j$. For each $x$ the preimage of the exceptional parameter set has area zero, since the displayed map is affine and nonsingular. We can therefore integrate the lower bound for any choice of $x$ on this path.

\paragraph{Passage to the selected point.}
On $A$ take $x=X$ and rational $t$ tending to $T$. Restrict the integral in $y$ at level $j$ to the fixed cube $Q_j(Z)$. If $|D_j(V)|\le L$, the limiting distance in the open inequality is at most $(L+\sqrt d)r_j$ for all $y$ in this cube. Continuity of the forecasts and Fatou's lemma at fixed $m$ give
\begin{equation*}
Y^*\ge c_L\int_1^2\!\int_0^1
          \sum_{j\le m}w_j(Z)\,1_{\{|D_j(V)|\le L\}}\,d\eta\,d\lambda .
\end{equation*}
All conditional expectations were taken at deterministic times. Thus $T$ may be selected using the full path. By Cauchy--Schwarz the integrated expected good weight on $A$ is at most $C\sqrt{p I_m^*(\mu)}$.

For fixed $\lambda,\eta$ apply Lemma~\ref{lem:tree} with $\mathcal I=\{1,\dots,m\}$, $B_j=1_{\{|D_j(V)|>L\}}$ and $b_j=r_j^{d-6}$. Its hypothesis follows from (H4) since the selected point itself witnesses the event. We have $v_j=w_j$. Integration in $\lambda,\eta$ and the good-weight estimate yield
\begin{equation*}
I_m^*(\mu)=p^2+\mathbb E[1_A\sum_{j\le m}w_j(Z)]
      \le C\big(p+\sqrt{p I_m^*(\mu)}\big).
\end{equation*}
This proves (H2) on sending $m\to\infty$, including $d=6$ with weights $\mu(Q_j)$. Analytic selection of a successful parameter and normalization give the upper bound of (H1).\qed

\subsection{Both inverse-image dimensions for the nonlinear system}\label{sec:heat.4}

Let $H$ be a parameter square of side $u=2^{-n}$ meeting $D$. Use (29)--(30) of the packing formula in Section~\ref{sec:packing.2} with $N=2$, $\ell_{1,j}=r_j^4,\ell_{2,j}=r_j^2$. Thus $j_n=\lceil n/4\rceil$ and $V_{n,j}=r_j^4\min(u,r_j^2)$ for $j\ge j_n$. Write $J_n$ for the resulting spatial quadratic form.

\paragraph{Local estimate.} If $\mu$ is the unnormalized law on an event of probability $p$ of a value selected in $D\cap H$, then
\begin{equation*}
J_n(\mu)\le C u^2 p .
 \tag{H5}\label{eq:H5}
\end{equation*}
The exponent two here comes from the area of the parameter square. We give the details of the localization, since the two parameter scales shrink at different rates.

It suffices to take large $n$ by (H2). Set $j_*=j_n$, so $u/16< r_{j_*}^4\le u$ and $V_{n,j_*}\asymp u^2$. In Section~\ref{sec:heat.2} and Section~\ref{sec:heat.3} use only levels $j_*\le j\le m$, with $z_j=\eta\min(u,r_j^2)$, $h_j$ unchanged. The same kernel and Gram bounds hold, since the shift in space is at most $r_j^2$. At level $j$ covering $D\cap H$ requires at most $C u^2/V_{n,j}$ parameter boxes. Thus (H4) for a list ending at level $j$ now costs $C u^2 r_j^d e^{-ck}/V_{n,j}$. In particular
\begin{equation*}
w_j(z)=V_{n,j}r_j^{-d}\mu(Q_j(z))\le C u^2.
\end{equation*}
For the occupation integral take the square enlarged by $3u$ on each side, still bounded away from time zero. For each first point the second-parameter band $q\asymp r_j$ occupies at most $CV_{n,j}$ area. All coarser lags are $O(r_{j_*})$ and go in the first band. The same grid summation as for (H3) gives
$\mathbb E Y_\epsilon^2\le C u^2 J_{n,\le m}(\mu)$. The disjoint future boxes have areas $V_{n,j}$, so the good-weight estimate is $C\sqrt{p u^2 J_{n,\le m}(\mu)}$. Now apply Lemma~\ref{lem:tree} with $b_j=u^2r_j^d/V_{n,j}$, so $v_j=w_j/u^2$. Multiply the conclusion by $u^2$ and integrate in $\lambda,\eta$. This gives
\begin{equation*}
J_{n,\le m}(\mu)\le C u^2 p+C\sqrt{p u^2 J_{n,\le m}(\mu)}.
\end{equation*}
This proves (H5).

\paragraph{Random subprobabilities.}
Both estimates apply to the mean $\mu=\mathbb E\xi$ of a random subprobability carried by the corresponding visited values, with $p=\mathbb E\|\xi\|$. Enlarge the probability space by an independent uniform variable and use it to sample from $\xi+(1-\|\xi\|)\delta_\partial$, with a cemetery state $\partial$. Such sampling is measurable by a Borel coding into $[0,1]$ and the quantile map. Off $\partial$, select a visiting parameter by measurable selection. The success probability is $p$ and the unnormalized law of the sampled value is exactly $\mu$. The preceding selection proofs apply on this product space with the original noise filtration pulled back to it. Neither the selected parameter nor its success event was required to be adapted. This gives (H2) and (H5) directly, including the logarithmic case.

\begin{theorem}[Inverse images for the nonlinear system]\label{thm:heatdimension}
For $S=U^{-1}(F)\cap D$, $F$ bounded Borel, the packing tail $\mathbb P(\dim_P S>\gamma)$ satisfies exactly the comparison (29) with these scales. The Hausdorff tail $\mathbb P(\dim_H S>\gamma)$ is comparable to
\begin{equation*}
\left[\inf\left\{J(\nu):\nu\in\mathcal P(F),\
       J_n(\nu)\le C_\nu 2^{-ns}\ \text{for every } n\ge1
                    \text{ and some }s>\gamma\right\}\right]^{-1}.
 \tag{H6}\label{eq:H6}
\end{equation*}
Here $0\le\gamma<2$. The comparison constants are uniform in $\gamma$ for targets in a fixed bounded box. In particular these tails, and after division by (H1) their conditional versions, are comparable to the corresponding tails for the linear system.
\end{theorem}

For the upper bounds select a random probability on time contacts on the successful event and zero elsewhere. For Hausdorff dimension use a Frostman witness at $s>\gamma$ with common finite constant $C_*$, exhausting by constants and rational exponents. For packing dimension use the infinitely-often witness in Section~\ref{sec:packing.1}. At level $n$ keep only time squares of witness mass at most $C_* 2^{-ns}$, using $C_*=1$ in the packing case. Let $\nu$ be the mean spatial pushforward of the entire witness with mass $p$. Denote the retained means from individual squares by $\nu_{n,H}$ and their sum by $\nu_n$. By (H2) and (H5),
\begin{equation*}
J(\nu)\le Cp,\qquad
 J_n(\nu_n)
 \ \le C u^{-2}\sum_H J_n(\nu_{n,H})\le C C_* 2^{-ns} p .
\end{equation*}
In the Hausdorff case $\nu_n=\nu$. Here $J\asymp I_{d-6}$, and the last inequality applies (H5) after dividing each retained random measure by $C_* 2^{-ns}$. In the packing case discard the exceptional spatial sets of summable $\nu_n$-mass from the proof of necessity in (29). Indeed $\nu_n\le\nu$ and $J_n(\nu_n)\le C 2^{-ns}$, so the dyadic stopping and Markov estimates used for (29) apply verbatim. The expected retained witness mass falling in these sets is summable. Almost every witness point is retained infinitely often and exceptional only finitely often when retained. This gives the limsup condition for $\nu/p$ as there. In the Hausdorff case simply normalize $\nu$.

For the lower bounds take normalized area times an eligible spatial probability. The deterministic product comparison (30) applies to the reference Gaussian kernels of scales $(1/4,1/2)$. The mollified contact measures of the packing proof have the same first and second moment inequalities by (D1)--(D3), since Section~\ref{sec:graph.2} compares widths at fixed smoothing. This applies to every restriction of the testing measure. The sufficiency proof for (29) now gives the packing lower bound without change. For (H6), the expected sum of squared masses of time cubes of level $n$ is at most $C J_n(\nu)$ by (30). Weight these sums by $2^{nq}$ with $\gamma<q<s$ and sum. The expected result is finite, uniformly in the smoothing. By compact restriction, Lusin continuity of the time code and the same weak limit argument as in (28), with probability at least $c/J(\nu)$ there is a nonzero contact measure with finite weighted sum. The sum controls its time $q$-energy by the neighboring-cube inequality. The probability lower bound comes from the first two moments of the total mass alone. The bound on the weighted sum may depend on $q,s$ and the testing probability, since the cutoff on that sum is sent to infinity as in (28). Thus the lower comparison constant is independent of the threshold.\qed

\subsection{Boundary conditions}\label{sec:heat.5}

The conclusions (H1), (H2), (H5) and Theorem~\ref{thm:heatdimension} hold on $[0,1]$ with homogeneous Neumann conditions, including boxes that reach an endpoint, and with homogeneous Dirichlet conditions for boxes in the spatial interior. In (H3) the enlarged integration domain stays inside the interval, and for Dirichlet it stays a positive distance from the boundary. The prediction estimate (H4) takes the following forms. Write $P^I$ for the interval semigroup and $a_j=r_j^2$, or $a_j=\min(u,r_j^2)$ in the localized argument.
\begin{itemize}
\item For Neumann use $D_j^\pm(t,x)=r_j^{-1}(P^I_{h_j}U(t,\cdot)(x\pm\eta a_j)-U(t,x))$. In (H4) take the plus sign on $x\in[0,1/2]$ and the minus sign on $x\in[1/2,1]$, with either choice at the midpoint.
\item For Dirichlet put $\delta=\operatorname{dist}([c_0,c_1],\{0,1\})$ and choose $j_0=j_0(D)\ge1$ with $r_{j_0}^2\le\delta/2$. Use $D_j^+$ for $n\ge j_0$ and lists $S\subset\{j_0,\ldots,n\}$ in (H4).
\end{itemize}
In both cases (H4) has the same right-hand side as on the line, with the local covering factor of Section~\ref{sec:heat.4} for a parameter square. The constants are uniform in the number and locations of the allowed levels. In the Dirichlet case they may depend on $\delta$. A positive constant diffusivity only changes constants by rescaling time and white noise.

Use the semigroup kernel
\begin{equation*}
G^I_w(x,y)=\sum_{m\in\mathbb Z}
    \left(G_w(x-y+2m)\ \pm\ G_w(x+y+2m)\right)
\end{equation*}
with plus for Neumann and minus for Dirichlet. These kernels are nonnegative with spatial integrals at most one. On the finite horizon, with $i+2j\le2$, differentiation and summation of the Gaussian images give
\begin{equation*}
|\partial_x^i\partial_w^j G^I_w(x,y)|
   \le C w^{-(1+i+2j)/2}\exp(-c|x-y|^2/w).
\end{equation*}
Indeed each image distance is at least $|x-y|$ and the remaining tails grow linearly in $|m|$. The squared spatial norm is $G^I_{2w}(x,x)\asymp w^{-1/2}$ at the prediction points. For Neumann use the direct image. For Dirichlet away from the endpoints the reflected terms are exponentially small for small $w$, and for the remaining times use strict interior positivity and compactness. Uniform upper bounds hold at all integration points.

Consequently the integrated derivative estimates and the proof of the Gram bound are unchanged. The $L^2$ metric bound for the space-time kernel follows by splitting the lag integral at $|x-y|^2$ for spatial increments and at $|\Delta t|$ for temporal increments, using the derivative bound above the split and the kernel norm below. For kernels with added lag $h_j$ the same bounds follow by integration over the shifted lags. In the frozen pair estimate the overlap is $G^I_{2w+h}(x,y)$. For $h\le l^4$, $w\le l^4$, the normalized overlap is bounded by $C\exp(-c|x-y|^2/l^4)$, less than $1/2$ on taking $c_{\rm sep}$ in Section~\ref{sec:densities.2} small. The case $h>l^4$ uses the independent normal as before. For (D2) divide the bridge into equal steps of $\sqrt{T-v}$, so that the conditional frozen variances are comparable to $r^2/n$ and the last interval still has length $r^4/n^2$.

For Neumann apply the covering argument separately on the two closed halves and add the bounds. Each sign is constant on its own half, so all kernel and continuity estimates apply there up to the midpoint. In the occupation argument the future rectangles point inward. Reversing the spatial shift preserves the absolute Jacobian, and the rectangles lie in the enlarged integration domain clipped to $[0,1]$.

For Dirichlet enlarge the spatial interval by $\delta/2$ on either side. At levels $j\ge j_0$ all the required future rectangles lie inside this enlargement. For (H2) the omitted levels contribute at most $p^2\sum_{1\le j<j_0}r_j^{6-d}$. For (H5) take $n$ large enough that $j_n\ge j_0$ and that the enlarged square stays in the spatial interior. The finitely many remaining $n$ follow from $J_n\le J$ and (H2), with a constant depending on the box.

This finishes the proof of Theorem~C and the asserted boundary versions of Theorem~\ref{thm:heatdimension}.

\subsection{An explicit formula for inverse dimensions}\label{sec:heat.6}

For additive noise with invertible constant diffusion and zero initial data on a Neumann interval, Bierm\'e, Lacaux and Xiao \cite[Theorem 4.3, (4.13)]{BLX} gave the Hausdorff formula below and positive-probability attainment under their Condition~(S). Their Gaussian packing bound \cite[Remark 2.9, (2.17)]{BLX} transfers by the same change of law, so together these results already give simultaneous attainment for regular targets in that setting. We extend these conclusions to state-dependent diffusion. See also Dalang, Khoshnevisan and Nualart \cite{DKNadd,DKN} on level sets and their projections. The change of slope occurs at codimension four, where all the intermediate scales contribute at the same order for a regular target.

\begin{corollary}[Inverse dimensions and regular targets]\label{cor:heatregular}
Under Theorem~C, including its interval versions, let $F\subset\mathbb R^d$ be nonempty and Borel, $S=U^{-1}(F)\cap D$, and $f(a)=\max\{0,\min(2-a/4,3-a/2)\}$. Then
\[
 \operatorname*{ess\,sup}\dim_H S=f(d-\dim_H F),\qquad
 \operatorname*{ess\,sup}\dim_P S\le f(d-\dim_P F).
\]
In particular if $\dim_H F=\dim_P F=\beta$, both essential suprema equal $f(d-\beta)$.

If $F$ is bounded and $\beta$-Ahlfors regular with $a=d-\beta<6$, then
\begin{equation*}
 \mathbb P\{\dim_H S=\dim_P S=\min(2-a/4,3-a/2)\}>0 .
 \tag{H7}\label{eq:H7}
\end{equation*}
For a bounded regular target with $a\ge6$ the inverse image is almost surely empty.
\end{corollary}

\begin{proof}
Work first with bounded targets. Write $M_j(\nu)=\sum_Q\nu(Q)^2$ over cubes of side $2^{-j}$ and $m_n=\lceil n/2\rceil$. Splitting the sum for $J_n$ where $r_j^2$ crosses $u=2^{-n}$ gives
\[
 J_n(\nu)=2^{-n}\sum_{j=\lceil n/4\rceil}^{m_n-1}2^{(d-4)j}M_j(\nu)
             +\sum_{j\ge m_n}2^{(d-6)j}M_j(\nu).
\]
If $\nu(B(x,r))\le C r^\beta$ for $x\in F$ and $0<r\le1$, then $M_j(\nu)\le C'2^{-j\beta}$. For $a=d-\beta<6$ this gives $J(\nu)<\infty$ and
\[
 J_n(\nu)\le C''
 \begin{cases}
 2^{-n(2-a/4)},&a<4,\\
 (1+n)2^{-n},&a=4,\\
 2^{-n(3-a/2)},&4<a<6 .
 \end{cases}
\]
A regular probability also has the matching lower bounds. Indeed a maximal $2^{-j}$-separated set in $F$ has $O(2^{j\beta})$ points by the lower ball bound, so only $O(2^{j\beta})$ cubes meet $F$. Cauchy--Schwarz gives $M_j(\nu)\ge c2^{-j\beta}$ for \emph{every} probability on $F$. For regular $F$ with $a\ge6$ this forces $J=\infty$ and (H1) gives polarity.

By Frostman's lemma take any $0<\beta<\dim_H F$, or use a point mass for $\beta=0$. Now (H6) gives positive probability at every nonnegative Hausdorff threshold below $f(d-\beta)$, proving the lower bound by approximation.

Conversely, for a witness in (H6) at $s>\gamma$ the terms at $j$ in $J_{4j}$ and $J_{2j}$ give
\[
 M_j(\nu)\le C 2^{-j(4s+d-8)},\qquad
 M_j(\nu)\le C 2^{-j(2s+d-6)} .
\]
Thus $\dim_H F\ge\max(4s+d-8,2s+d-6)$, since every smaller positive exponent gives finite energy by the neighboring-cube comparison. This implies the claimed upper bound.

For a positive packing tail choose $\nu$ in (29). On a set of positive $\nu$-mass we can fix $s>\gamma$ such that $\Phi_n(\nu,x)\le2^{-ns}$ infinitely often. At each of those $n$, the terms at $j=\lceil n/4\rceil$ and $j=m_n$ give respectively
\[
 \nu(Q_{\lceil n/4\rceil}(x))\le C 2^{-\lceil n/4\rceil(4s+d-8)},\qquad
 \nu(Q_{m_n}(x))\le C 2^{-m_n(2s+d-6)} .
\]
Restrict and normalize. Section~\ref{sec:packing.1} gives $\dim_P F\ge\max(4s+d-8,2s+d-6)$, proving the packing bound. Exhaustion extends both conclusions to unbounded $F$ by countable stability and continuity of $f$.

Finally for regular $F$ and $a<6$, a single regular $\nu$ works in (H6) for every $\gamma<f(a)$ with $\gamma\ge0$. The lower bound $c/J(\nu)$ is uniform in $\gamma$. Let $\gamma\uparrow f(a)$ and use $\dim_H S\le\dim_P S\le f(a)$ almost surely to obtain (H7).
\end{proof}

For $F=\{z\}$ the common essential supremum is $7/4,3/2,5/4,1,1/2$ for $d=1,2,3,4,5$, respectively. Each fixed level is polar for $d\ge6$.

\clearpage
\appendix

\section{The joint conditional law}\label{sec:conditional}

Let $S=g(G\cap\Gamma)$ for a Borel target and Borel label as in Section~\ref{sec:packing}, and put
$A=\{S\ne\varnothing\}$, $H=\dim_H S$, $P=\dim_P S$. The following limit formula uses the finite-dimensional laws of any continuous field with a deterministic positive H\"older exponent almost surely. The formula takes a supremum over deterministic compact sets and sequences after passing to the limit at fixed data. There is no prescribed convergence rate.

\paragraph{Finite tests.}
First bound the labels in a closed cube. Choose a compact subset $K$ of the Borel relation
\[
 R=\{(t,x,\operatorname{code}(g(t,x))):(t,x)\in G\}
\]
using half-open dyadic addresses with consistent endpoints. For each length-$n$ word take an internal $2^{-n}$-net of the $(t,x)$ projection of its cylinder in $K$, empty if the cylinder is empty. Mark the word if $|X(t)-x|\le 2^{-n\beta}$ at some sample, with $0<\beta<1$ strictly below the H\"older exponent. Test for a probability vector on marked words, writing $m_v$ for the total mass below prefix $v$.
\begin{itemize}[nosep]
\item For $A$ require only a mark.
\item For $H>h$ require $m_v\le C2^{-js}$ at each depth $j\le n$ for fixed rational $s>h$ and integer $C\ge1$.
\item For $P>p$ fix rational $q>p$ and integers $0=N_0<N_1<\cdots$. In each block $(N_{i-1},N_i]$ with $N_i\le n$, require mass at least $1-2^{-i}$ on words having a prefix of depth $j$ in that block with $m_v\le 2^{-jq}$. Use one vector for all blocks.
\item For both thresholds require separate feasible vectors on the same marked tree.
\end{itemize}
For the packing constraint enumerate the sets of prefixes declared small in each completed block. For each choice impose the mass bounds on these prefixes and the lower bound on the mass of the union of their descendant leaves. This is a finite union of closed linear tests. Let $b_n(\theta)$ be the feasibility probability with fixed data $\theta$, including $K$. For a centered Gaussian field let $\Sigma_n$ be its covariance matrix at the distinct sampled parameters. Then
\begin{equation*}
 b_n(\theta)=\int 1_{\{\text{feasible for marks from }\Sigma_n^{1/2}z\}}\,d\gamma_n(z)
 \tag{33}\label{eq:33}
\end{equation*}
for standard Gaussian law $\gamma_n$ of the appropriate dimension, also when $\Sigma_n$ is singular.

\begin{proposition}[Joint law]\label{prop:joint}
For $h,p\ge0$ the four probabilities $b_A,b_H,b_P,b_{HP}$ of the indicated events, each intersected with $A$, are respectively
\begin{equation*}
 \sup_\theta\lim_{n\to\infty} b_n(\theta).
 \tag{34}\label{eq:34}
\end{equation*}
For unbounded labels take the supremum also over increasing label cubes. If $b_A>0$, then
\begin{equation*}
 \mathbb P(H\le h,\ P\le p\mid A)=1-(b_H+b_P-b_{HP})/b_A .
 \tag{35}\label{eq:35}
\end{equation*}
\end{proposition}

\begin{proof}
For fixed data the finite indicators converge almost surely to feasibility on the true contacts in $K$ with all prefix constraints. Indeed all words of true contacts are eventually marked uniformly by H\"older continuity. Conversely, on infinitely many successes lift masses to marked samples in $K$ and take simultaneous weak subsequences. The limits lie on contacts by continuity. Every fixed constraint passes to the limit by clopenness of cylinders and closedness of the tests. Any such witnesses imply the indicated dimension bounds by Frostman's lemma, summability of the block failures and the criterion of Section~\ref{sec:packing.1}.

For the converse, at arbitrarily small loss of probability fix exponents strictly between the thresholds and the dimensions, using a little extra slack for packing. Select witness probabilities on contact triples in $R$ as in Section~\ref{sec:packing.1}, or one contact for $A$. Tightness of their summed mean allows one deterministic compact $K$ retaining at least half of each mass except on an event of arbitrarily small probability. Restrict and normalize. The Hausdorff constant at most doubles and can be bounded by a fixed integer at arbitrarily small further loss. The packing slack preserves the infinitely-often test at $q$. Given $N_{i-1}$, the mass with no small prefix in $(N_{i-1},N_i]$ tends to zero almost surely on the retained event as $N_i$ grows. Choose deterministic $N_i$ so that on this event the probability of a mass loss above $2^{-i}$ is below $\varepsilon 2^{-i}$. All blocks then hold together at cost at most $\varepsilon$. This proves (34) by countable stability and (35) by inclusion-exclusion.
\end{proof}

\paragraph{Choice of compact sets.}
For compact $G$ and continuous $g$ one can use just one compact relation by admitting all closed-cube addresses. The measure criteria remain equivalent since each ball of radius comparable to the mesh meets boundedly many cylinders at that depth. More generally, represent nonempty $R$ as a continuous image of Baire space. It suffices to take images of $\prod_j\{0,\dots,M_j\}$ with arbitrary integer bounds $M_j$, since witnesses lift by measurable selection and their summed mean is tight on Baire space.

\paragraph{Heat systems.}
For Section~\ref{sec:heat}, (33) has a Gaussian-input version by an inner limit. Use $m$ Picard steps from the exact initial heat flow. On a mesh $1/L$ freeze the previous iterate at the lower time and a fixed spatial point of each cell, restricting space to $[-L,L]$ on the line. Keep the heat kernels exact up to each queried time. At finitely many samples this recursion uses finitely many Gaussian white noise integrals with covariances given by kernel inner products on the cells.

For fixed $m$ there is $L^2$ convergence at each sample as $L\to\infty$. Induct on the iterate. The heat metric increment bound away from zero is uniform in the mesh by bounded predictable coefficients, so convergence at fixed positive-time arguments extends to their grid representatives. Apply dominated convergence with the kernel and its square by Lipschitz continuity and isometry. Then let $m\to\infty$ by Picard convergence. At fixed $n$ the simultaneous errors are at most $2^{-n\beta}/2$ with probability tending to one in these iterated limits. Hence the iterated upper limit of feasibility probabilities lies between the true probabilities at half and twice the marking radius. Both have the same limit in (34).
\clearpage
\phantomsection

\end{document}